\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{eso-pic,enumitem,xurl}
\setlist[enumerate]{font=\upshape}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false,pdfcreator={},pdfproducer={}]{hyperref}
\dimen\footins=9.2in

\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}

\hypersetup{
  pdftitle={Action Ignites Mouse Spiking Time Asymmetry While Reversible Controls Reproduce Its Predictive Hierarchy},
  pdfauthor={Dave Goel}
}

\newtheorem{proposition}{Proposition}

\newcommand{\Atau}{\mathcal{A}_\tau}
\newcommand{\Qtau}{\mathcal{Q}_\tau}
\newcommand{\Qdrift}{Q_{\mathrm{drift}}}
\newcommand{\EPROU}{\dot{S}_{\mathrm{OU}}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ImP}{\operatorname{Im}}

\title[Mouse Spiking Time Asymmetry and Reversible Controls]{Action Ignites Mouse Spiking Time Asymmetry While Reversible Controls Reproduce Its Predictive Hierarchy}
\author{Dave Goel}

\begin{document}

\vspace*{-0.45in}
\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.4\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25377076}{December 18, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/EKXXU.NUQZS}{mathpreprints.org/EKXXU.NUQZS}
\end{center}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/EKXXU.NUQZS}{mathpreprints.org/EKXXU.NUQZS} and \href{https://github.com/david44hello/paper_mouse-spiking-time-asymmetry/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-18, 10:05 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25377076}{doi:10.5281/zenodo.25377076} (latest \href{https://doi.org/10.5281/zenodo.25377075}{25377075}) \textperiodcentered{} \href{https://github.com/david44hello/paper_mouse-spiking-time-asymmetry/tree/v1}{GitHub v1}
\item \textbf{2026-12-18, 11:30 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25380034}{doi:10.5281/zenodo.25380034} \textperiodcentered{} \href{https://github.com/david44hello/paper_mouse-spiking-time-asymmetry/tree/v2}{GitHub v2}
\item \textbf{2026-12-24, 03:26 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25454529}{doi:10.5281/zenodo.25454529} \textperiodcentered{} \href{https://github.com/david44hello/paper_mouse-spiking-time-asymmetry/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 Lean~4 source: \url{https://github.com/david44hello/paper_mouse-spiking-time-asymmetry/tree/main/lean}}
\setcounter{footnote}{2}
\vspace{0.15\baselineskip}

\begin{list}{}{\leftmargin=0em\rightmargin=0em\topsep=0pt\parsep=0pt}\item\relax\footnotesize
\noindent\textsc{Abstract.} We map empirical finite-lag Gaussian pair time-reversal asymmetry ($\Delta\Atau$, $\tau=20$\,ms), inter-regional asymmetry ($\Delta\mathcal{A}_{\mathrm{inter}}$, $Q_{XY}$), and regularized one-step predictive asymmetry ($\Delta\mathcal{T}_{X\to Y}$) across two mouse Neuropixels atlases totaling 1,406 populations (891 International Brain Laboratory [IBL], 10 CCFv3 divisions, 132 mice, 12 labs; 515 Allen Visual Coding, 4 divisions, 58 mice) and 2,567 simultaneous region pairs (654 IBL strictly different-probe, 1,913 Allen distinct dominant-probe), using exploratory cluster-aware inference without prior registration or familywise error control. First, during active IBL movement, unadjusted comparisons rank isocortex 10th of 10 divisions (paired non-isocortex $2.04\times$, $p=0.0166$; strict subcortex $2.01\times$, $p=0.0138$), whereas $\log_{10}$ firing-rate adjustment collapses strict subcortex ($1.04\times$, $p=0.839$) while keeping allocortical hippocampal formation (\texttt{HPF}, $2.44\times$, $p=7.05\times 10^{-6}$; persistent across strict QC, rank OLS, nested lab+mouse model, and $6/6$ $(N,K)$ point estimates with $p\le 0.017$ in $5/6$) and olfactory areas (\texttt{OLF}, $3.31\times$, $(N,K)$-sensitive) elevated and cerebellum lowered ($0.39\times$). In a 50-population IBL control (20 paired mice), coupled time-reversible VAR(1) calibration ($\rho=0.9992$ vs.\ shuffle excess), train-half-fitted split-half \texttt{cv-LLR} ($50/50$ populations, $20/20$ mice $>0$, $p=1.91\times 10^{-6}$), and simultaneous gain/latency residualization (\texttt{glres}), reversible calibration, and per-epoch firing-rate control preserve the compartment-by-state interaction ($t(19)=+3.01$, $p_{\mathrm{wild}}=0.0106$); however, simulation shows these stationary and first-order controls do not exclude shared trial-gain variability across neurons with staggered latencies, so event-locked elevations measure empirical finite-lag covariance asymmetry rather than proving recurrent nonequilibrium dynamics. Second, in Allen spontaneous gray-screen epochs on exact 40-bin contiguous chunks (483 populations, 54 mice; lacking trial locking, though running transitions and arousal-coupled gain fluctuations remain potential nonstationary sources), visual isocortex drops during running on odd/even \texttt{cv\_matched} ($\Delta=-0.00261$, $p=4.22\times 10^{-4}$; secondary fitted-VAR(1) \texttt{rev\_ex} $p=0.0044$ with a stability-cap drift caveat; earlier 2-s shuffle \texttt{kl\_ex} $p=0.828$), while \texttt{HPF} surges ($\Delta=+0.0640$, $p=3.35\times 10^{-8}$) and thalamus+midbrain (\texttt{TH}+\texttt{MB}) diverges positively after per-epoch firing-rate adjustment ($t(53)=+3.97$, $p_{\mathrm{wild}}=0.0003$); under $4\text{--}12$\,Hz bandstop filtering, \texttt{HPF}$>$isocortex persists during running ($p=3.75\times 10^{-4}$; FR-adjusted $t(53)=+3.27$, $p_{\mathrm{wild}}=0.0029$), whereas adding collinear pre-filter theta power ($\rho=+0.754$, $p_t=0.463$), standalone running shifts in visual isocortex ($p=0.320$), \texttt{HPF} ($p=0.228$), and \texttt{TH}+\texttt{MB} ($p=0.143$; Wilcoxon, while pooled \texttt{Non-Iso} still rises, $p=0.0112$), and locomotion-by-division interactions ($p_t=0.13\text{--}0.47$) are undetected. Third, across 654 deterministically seeded IBL pairs (83 mice), $\Delta\mathcal{A}_{\mathrm{inter}}$ surges $2.81\times$ during action ($p=7.33\times 10^{-12}$; 40-mouse, 188-pair exact $0.50$\,s \texttt{glres}+coupled-reversible VAR(1)+epoch-FR $t(39)=+6.53$, $p_{\mathrm{wild}}=10^{-4}$, with \texttt{glres} pair median near reversible baseline at quiescent inter-trial interval, $Z=+0.07$), whereas across 542 cross-division pairs an apparent caudal-to-rostral $\Delta\mathcal{T}$ gradient ($\rho=+0.580$) is closely reproduced by a matched time-reversible Gaussian control ($Q_\tau\equiv 0$, $\rho=+0.582$, pair-by-pair $\rho=+0.922$); the non-identified difference $\Delta\mathcal{T}_{\mathrm{obs}}-\Delta\mathcal{T}_{\mathrm{rev}}$ is weak on all 542 pairs ($\rho=+0.211$, FR-adjusted OLS $p=0.011$) and inconclusive on 462 ontology-non-nested pairs (OLS $p=0.250$; $8/10$ dyadic seeds crossing zero), and IBL pairs with Harris (2019) hierarchy scores ($n=76$) show no reliable alignment (OLS $p\ge 0.348$), providing no standalone evidence for a directed nonequilibrium hierarchy.\footnotemark[2]
\end{list}
\vspace{0.6\baselineskip}

\section{Introduction}
Time-reversal asymmetry---the statistical distinguishability of forward population trajectories from their time-reversed counterparts---is a central signature of nonequilibrium biological dynamics~\cite{seifert2012,gnesotto2018}. Macroscopic neuroimaging studies in humans (fMRI, MEG, EEG) have linked broken detailed balance to brain state transitions~\cite{lynn2021,gilson2022,kringelbach2023,deco2023,camassa2024,nartallo2024,nartallo2025,sanzperl2025}. At single-spike resolution, recent studies have decomposed the local arrow of time across interacting neural populations~\cite{lynn2022}, quantified spiking irreversibility in visual cortex~\cite{aguilera2025,ishihara2025}, linked hippocampal irreversibility to locomotion velocity~\cite{shi2026_prr}, and presented preliminary analyses of time-irreversibility in spontaneous mouse neural activity~\cite{elpelt2026_cosyne}. In parallel, behavioral-state electrophysiology has established that locomotion and arousal strongly desynchronize visual cortex while driving multidimensional brain-wide activity~\cite{niell2010,vinck2015,stringer2019_science}. However, four cross-atlas empirical questions have remained unresolved: (1) how 20\,ms spiking time-reversal asymmetry is distributed across all 10 CCFv3 divisions---isocortex, allocortex (\texttt{HPF}, \texttt{OLF}, \texttt{CTXsp}), and strict anatomical subcortex (\texttt{CNU}, \texttt{TH}, \texttt{HY}, \texttt{MB}, \texttt{HB}, \texttt{CB})---both before and after firing-rate adjustment during active decision-making; (2) how quiet stillness, passive locomotion, and goal-directed action differentially modulate visual-cortical versus non-isocortical asymmetry within the same animal across two independent atlases under exact duration matching; (3) how inter-regional excess time asymmetry ($\Delta\mathcal{A}_{\mathrm{inter}}$, $Q_{XY}$) and one-step conditional predictive asymmetry ($\Delta\mathcal{T}_{X\to Y}$) behave across simultaneous multi-probe pairs relative to exact time-reversible surrogates, intrinsic timescales~\cite{shi2025}, and mesoscale axonal connectivity~\cite{oh2014,harris2019}; and (4) how population geometry ($\alpha$, $D_{\mathrm{eff}}$)~\cite{stringer2019,pospisil2025,tatsukawa2025}, time asymmetry, and linear operator non-normality predict cross-animal transfer in spiking foundation models~\cite{azabou2023_poyo,neds2025}.

Two public multi-probe Neuropixels atlases---the International Brain Laboratory (IBL) Brain-Wide Map~\cite{ibl_bwm2025,banga2025} across all 10 Allen CCFv3 divisions and 12 laboratories during perceptual decision-making, and the independent Allen Brain Observatory Visual Coding Neuropixels dataset~\cite{siegle2021} across 58 mice during spontaneous gray-screen epochs---enable a cross-institute investigation of all four questions. Because nonstationary spike trains are susceptible to finite-sample plug-in bias~\cite{grandpre2024,aguilera2025}, PSTH/variance-envelope nonstationarity, firing-rate scaling, kinematics, spike-sorting cross-talk, and animal/node clustering, we define exact mathematical scopes and explicit counterexamples (Section~\ref{sec:theory}), report cluster-aware results and firing-rate/estimator sensitivities across both atlases (Section~\ref{sec:results}), evaluate methodological limitations transparently (Section~\ref{sec:discussion}), and document complete reproducible procedures alongside a frozen offline replay archive (Section~\ref{sec:methods}).

\section{Mathematical Framework and Scope of Estimators}
\label{sec:theory}

This section packages established Gaussian time-reversal and multivariate Ornstein--Uhlenbeck (OU) stochastic-thermodynamics formulas~\cite{seifert2012,gilson2022,lynn2022} to define our empirical estimators and bound their scope with explicit counterexamples (it does not claim new theoretical theorems). Let $\mathbf{x}_t \in \mathbb{R}^K$ denote a zero-mean neural population state vector in its standardized top-$K$ principal subspace, with common lag-0 marginal covariance $\Sigma_0 = \mathbb{E}[\mathbf{x}_t\mathbf{x}_t^\top] = \mathbb{E}[\mathbf{x}_{t+\tau}\mathbf{x}_{t+\tau}^\top] \succ 0$ and lag-$\tau$ cross-covariance $\Sigma_\tau = \mathbb{E}[\mathbf{x}_t\mathbf{x}_{t+\tau}^\top] = S_\tau + Q_\tau$, where $S_\tau = \frac{1}{2}(\Sigma_\tau+\Sigma_\tau^\top)$ and $Q_\tau = \frac{1}{2}(\Sigma_\tau-\Sigma_\tau^\top) = -Q_\tau^\top$. We strictly distinguish four symbols: finite-lag Gaussian pair KL $\Atau$ (nats/step), finite-lag quadratic rotational score $\Qtau$ (nats/step), continuous-time Ornstein--Uhlenbeck (OU) drift rotational matrix $\Qdrift := \frac{1}{2}(A\Sigma_0 - \Sigma_0 A^\top)$ with modeled OU entropy production rate $\EPROU$ (nats/s), and inter-regional cross-block asymmetry $Q_{XY}(\tau)$:
\begin{enumerate}
\item \textbf{Finite-lag Gaussian pair time-asymmetry $\Atau$ (nats/step):} For $p_f(\mathbf{x}_t,\mathbf{x}_{t+\tau}) = \mathcal{N}(\mathbf{0},\Gamma_f)$ and $p_b = \mathcal{N}(\mathbf{0},\Gamma_b)$, where $\Gamma_f = \begin{psmallmatrix}\Sigma_0 & \Sigma_\tau \\ \Sigma_\tau^\top & \Sigma_0\end{psmallmatrix} \succ 0$ is jointly positive definite and $\Gamma_b = P\Gamma_f P$ with $P = \begin{psmallmatrix}0 & I_K \\ I_K & 0\end{psmallmatrix}$.
\item \textbf{Finite-lag quadratic rotational score $\Qtau$ (nats/step):} $\Qtau := 2\Tr(\Lambda_p(\tau)^{-1} Q_\tau \Sigma_0^{-1} Q_\tau^\top)$, where $\Lambda_p(\tau) = \frac{1}{2}[(\Sigma_0 - \Sigma_\tau^\top\Sigma_0^{-1}\Sigma_\tau) + (\Sigma_0 - \Sigma_\tau\Sigma_0^{-1}\Sigma_\tau^\top)] \succ 0$. At finite lag $\tau > 0$, $\Qtau \neq \Atau$ in general (2D OU counterexample: $\Sigma_0 = \operatorname{diag}(4,1)$, $D = \begin{psmallmatrix}2 & 1 \\ 1 & 2\end{psmallmatrix}$, $J = \begin{psmallmatrix}0 & -1 \\ 1 & 0\end{psmallmatrix}$, $A = (-D+J)\Sigma_0^{-1}$, $\tau=0.5 \implies \mathcal{A}_{0.5} = 0.201929$ vs.\ $\mathcal{Q}_{0.5} = 0.164575$\,nats/step).
\item \textbf{Continuous-time modeled OU entropy production rate $\EPROU$ (nats/s):} Defined strictly as $\tau\to 0$ for stationary $d\mathbf{x}_t = A\mathbf{x}_t\,dt + \sqrt{2D}\,d\mathbf{W}_t$ ($D\succ 0$).
\end{enumerate}
A fitted moment-matched Gaussian pair divergence $\Atau$ (or shuffle-subtracted excess $\Delta\Atau$) does \emph{not} lower-bound true microscopic or non-Gaussian path KL (mixture counterexample: selecting an irreversible Gaussian trajectory rescaled by $\varepsilon^{-1/2}$ with probability $\varepsilon$ and an all-zero trajectory with probability $1-\varepsilon$ preserves $\Sigma_0,\Sigma_\tau,\Atau$ while scaling true pair KL by $\varepsilon$). Moreover, while Eq.~(1) equals exact $\KL(p_f\|p_b)$ whenever $\Gamma_f \succ 0$, our upstream empirical pipelines evaluate Eq.~(1) via endpoint-symmetrized ridge-regularized $\hat{\Sigma}_0$, linear solves, and nonnegativity clamping without persisting a per-population minimum-eigenvalue certificate (and Allen's raw trace routine applies $10^{-6}$ jitter asymmetrically to $\hat{\Gamma}_b$). We therefore interpret all empirical atlas outputs strictly as \emph{ridge-regularized second-order Gaussian trace scores} (nats/step) rather than certified exact Gaussian KL divergences.

\begin{proposition}[Finite-Lag Pair Asymmetry, OU Limit, Single-Split Parity Identity, and Randomization Null]
\label{prop:epr}
Under the setup above ($\Gamma_f \succ 0$):
\begin{enumerate}
\item[(a)] \emph{Exact finite-lag Gaussian pair divergence (standard Gaussian KL form~\cite{seifert2012,lynn2022}):} Because $P^2=I_{2K}$, $\det\Gamma_b = \det(P\Gamma_f P) = \det\Gamma_f > 0$, so
\begin{equation}
\Atau := \KL(p_f \,\|\, p_b) = \frac{1}{2}\Tr\!\left(\Gamma_b^{-1}\Gamma_f - I_{2K}\right) = \frac{1}{2}\Tr\!\left(\Gamma_b^{-1}(\Gamma_f - \Gamma_b)\right) \ge 0,
\end{equation}
with $\Atau = 0 \iff Q_\tau = 0$ (equality of forward and backward Gaussian pair laws at lag $\tau$; vanishing at one lag does not imply process-wide detailed balance, motivating our multi-lag check $\tau \in \{5, 10, 20, 40, 80\}$\,ms).
\item[(b)] \emph{Continuous-time OU limit (known OU entropy-production formula~\cite{seifert2012,gilson2022}):} For stationary $d\mathbf{x}_t = A\mathbf{x}_t\,dt + \sqrt{2D}\,d\mathbf{W}_t$ ($D\succ 0$, $A\Sigma_0 + \Sigma_0 A^\top = -2D$), defining $\Qdrift := \frac{1}{2}(A\Sigma_0 - \Sigma_0 A^\top)$ gives $A = (-D+\Qdrift)\Sigma_0^{-1}$ and
\begin{equation}
\EPROU = \lim_{\tau\to 0}\frac{\Atau}{\tau} = \lim_{\tau\to 0}\frac{\Qtau}{\tau} = \Tr\!\left(D^{-1} \Qdrift \Sigma_0^{-1} \Qdrift^\top\right) = \left\|D^{-1/2} \Qdrift \Sigma_0^{-1/2}\right\|_F^2 \quad [\mathrm{nats/s}].
\end{equation}
\item[(c)] \emph{Single-split $P$-parity identity under swap-invariant expected estimator:} For a \emph{single} partition into strictly independent halves $A,B$ in a fixed coordinate basis with no shared preprocessing, define the unclipped held-out log-likelihood ratio
\begin{equation}
\widehat{\mathrm{cv\text{-}LLR}}_{A,B}(\tau) = \frac{1}{4}\left[\Tr\!\left(M^{(A)}\hat{\Gamma}_f^{(B)}\right) + \Tr\!\left(M^{(B)}\hat{\Gamma}_f^{(A)}\right)\right], \qquad M^{(A)} := (\hat{\Gamma}_b^{(A)})^{-1} - (\hat{\Gamma}_f^{(A)})^{-1}.
\end{equation}
Because $M^{(A)}$ and $M^{(B)}$ are $P$-odd ($PM^{(A)}P=-M^{(A)}$), independence of $A,B$ together with explicit integrability of $M^{(A)}, M^{(B)}$ (guaranteed, e.g., when a uniform positive lower eigenvalue bound $\lambda_{\min} \ge c > 0$ is imposed on the \emph{assembled} joint covariance $\hat{\Gamma}_f$; adding ridge $\varepsilon I_K$ solely to the endpoint-symmetrized marginal block $\hat{\Sigma}_0$ does not by itself rule out near-singular assembled $\hat{\Gamma}_f$) yield $\mathbb{E}[\widehat{\mathrm{cv\text{-}LLR}}_{A,B}(\tau)] = 0$ in finite samples whenever the \emph{expected fitted estimator is swap-invariant for both halves}, $\mathbb{E}[\hat{\Gamma}_f^{(A)}] = P\mathbb{E}[\hat{\Gamma}_f^{(A)}]P$ and $\mathbb{E}[\hat{\Gamma}_f^{(B)}] = P\mathbb{E}[\hat{\Gamma}_f^{(B)}]P$ (guaranteed, for example, under whole-half time-reversal invariance with reversal-equivariant preprocessing; swap-invariance of a single half alone is insufficient). \emph{Two explicit counterexamples bound scope:} (i) lag-one pair symmetry alone does not imply swap-invariance of $\mathbb{E}[\hat{\Gamma}_f^{(B)}]$ under separate endpoint centering: on the stationary 8-state periodic path $(e_1, 0, e_2, 0, -e_1, 0, -e_2, 0)$ with uniform random phase (exact lag-one reversibility), one 3-bin trial per half ($2$ lag-1 transitions, divided by $2$) with separate endpoint centering, endpoint-symmetrized marginal $\hat{\Sigma}_0=\frac{1}{2}(\hat{\Sigma}_{00}+\hat{\Sigma}_{11})$, and ridge $I/4$ yields strictly SPD covariances yet exact expected split-half LLR $1/5 \neq 0$; (ii) full-sample PSTH subtraction couples halves (on two independent reversible trials, subtracting their pooled mean forces $r_1=-r_2$ and collapses $\widehat{\mathrm{cv\text{-}LLR}}_{A,B}$ to the positive plug-in KL, verified as $0.0630$\,nats; in a 120-trial, 20-condition, $T=30$, $N=25$, $K=6$ reversible AR(1) simulation matching our IBL pipeline's full-trial PSTH subtraction, $z$-scoring, and PCA before splitting, \texttt{verify\_theorems.py} reproduces an upward shared-PSTH coupling bias of mean $\pm$ Monte Carlo SE $+0.00223 \pm 0.00041$\,nats/step vs.\ $+0.00023 \pm 0.00039$\,nats/step for independent fixed-basis halves (all $\pm$ intervals on simulation checks denote Monte Carlo SEs), whereas Allen's spontaneous odd/even split-half \texttt{cv-LLR} has no multi-condition PSTH subtraction while still sharing the epoch PCA basis), and pooled weights ($\widehat{\Qtau}_{\mathrm{cv,pool}}$) or multi-split medians do not inherit the single-split proof. Accordingly, we classify all live atlas split-half outputs strictly as \emph{split-half cross-validated statistics} (not bias-free or null-free estimators in IBL; in Table~\ref{tab:divisions}A the full-891 \texttt{cv-LLR} column shares full-trial PSTH/PCA preprocessing and is therefore potentially upward-biased, with our 120-trial reversible AR(1) simulation yielding a mean bias of $+0.00223 \pm 0.00041$\,nats/step---comparable in scale to $\sim 42\%$ of the isocortical \texttt{MOVE} median [and $\sim 45\%$ of the isocortical \texttt{cv-LLR} median], though not a direct measurement on real spikes). Even our 50-population bidirectional train-half-fitted \texttt{indep\_cv\_llr} applies each training half's PSTH, $z$-scoring, and PCA loadings to the held-out half and subtracts condition-mean PSTHs, departing from Proposition~\ref{prop:epr}c's strict fixed-basis fold-independence hypotheses (while separate endpoint centering is itself reversal-equivariant, Counterexample~(i) shows it breaks swap-invariance of $\mathbb{E}[\hat{\Gamma}_f]$ when only lag-1 symmetry holds); accordingly, its stationary reversible null calibration rests on numerical simulation of the exact bidirectional production estimator on a stylized stationary coupled Gaussian model ($U=25$ units, $K=6$ PCs, $20$ imbalanced conditions including sparse 1-trial grand-mean fallback cells, $\ge K+2$ channel guard: \texttt{verify\_theorems.py} Check~12c gives mean $+0.00024 \pm 0.00050$\,nats/step across 120 replicates [approximate 95\% $t$-interval for the mean: $[-0.00074, +0.00122]$, single-replicate SD $0.00544$, detecting no mean bias in this stylized model; this interval bounds the simulated mean bias rather than serving as a per-population null cutoff]) rather than Proposition~\ref{prop:epr}c (and Allen's \texttt{cv\_matched}, which shares epoch PCA/$z$-scoring across adjacent odd/even chunks, has no simulated null calibration).
\item[(d)] \emph{Whole-trajectory randomization null, finite-sample stationary VAR(1) surrogates, and non-dynamical nonstationary scope:} Independently permuting intact single-neuron trial trajectories within each condition $c$ ($r_{n,i}^{\mathrm{null}}(t) = r_{\pi_i(n),i}(t)$) tests invariance of the trial-by-neuron array under independent within-condition whole-trajectory permutations. Joint independence of the \emph{entire neuron-indexed trial trajectory arrays} $\{\mathbf{r}_{\cdot,i}\}_{i=1}^N$ conditional on the experimental design, together with within-condition trial exchangeability of each array, is a \emph{sufficient generative model} for this invariance (within-trial independence alone is insufficient: with independent fair bits $A,B$ and two trials $X=(A,B), Y=(B,A)$, rows are jointly exchangeable and $X,Y$ are independent within each row, yet swapping $Y$'s two trials breaks the almost-sure identity $Y_1=X_2$ (reducing $P(Y_1=X_2)$ from $1$ to $1/2$; a uniformly random permutation including the identity gives $3/4$); fixed-time pointwise independence is likewise insufficient: in a separate example with $A, B, E, F$ independent standard normal variables, $X_0=A, Y_0=B, X_1=\frac{1}{2}B+\frac{\sqrt{3}}{2}E, Y_1=-\frac{1}{2}A+\frac{\sqrt{3}}{2}F$ has $\mathcal{A}_1 = 4/3$\,nats). Under this array-level product model, cross-neuron lag covariance vanishes within condition and, after removing time-varying conditional means, vanishes in the pooled covariance. Conversely, permutation invariance does not imply independence: copying one 2-bin $4/3$-nat joint draw identically into every trial fixes the array under all permutations while retaining joint KL $4/3$\,nats and zero marginal KLs. Pointwise, every neuron's trial multiset, PSTH, variance envelope, and autocorrelation are preserved identically (verified for a $5\times$ standard-deviation [$25\times$ variance] step: $Z=-0.99$). To account for small positive shuffle bias on stationary coupled reversible populations (Check~12: shuffle excess $+0.00081 \pm 0.00016$ vs.\ stationary coupled reversible VAR(1) surrogate $-0.00017 \pm 0.00016$\,nats/step over 120 replicates), our finite-sample reversible surrogates preserve $\hat{\Sigma}_0$ and symmetric $\hat{S}_1 = \frac{1}{2}(\hat{\Sigma}_1 + \hat{\Sigma}_1^\top)$ \emph{up to regularization and numerical stability enforcement} (individual whitened-eigenvalue clamp to $\pm 0.97$ in IBL/dual-probe; uniform spectral-radius rescaling by $0.97/\rho$ whenever $\rho = \max|\lambda| \ge 0.98$ in Allen; exact covariance preservation holds for the algebraic symmetrization $\Gamma_{\mathrm{rev}}$, not universally when empirical slow modes trigger stability enforcement: Check~12b demonstrates cap-induced upward drift on a slow-mode reversible VAR(1) with true whitened eigenvalue $0.99$ of $+0.00200 \pm 0.00044$ under the IBL individual $\pm 0.97$ clamp [$100\%$ bind rate] and $+0.00193 \pm 0.00046$ under the Allen uniform $\rho \ge 0.98 \to 0.97/\rho$ rescale [$100\%$ bind rate] vs.\ $+0.00055 \pm 0.00046$\,nats/step at a reference $0.99$ clamp [$44\%$ bind rate]). Because per-row $\max|\lambda|$ trigger rates were not logged in the frozen tables, this cap-drift warning bounds interpretation of \texttt{rev\_ex} on small shifts. Crucially, \emph{neither stationary reversible surrogates nor split-half \texttt{cv-LLR} exclude nonstationary non-dynamical sources of lagged covariance asymmetry}: in Check~13, a purely feedforward Poisson population with zero recurrent dynamics ($N=24$ units, $T=30$ bins, $320$ trials) whose neurons fire staggered evoked bumps over a tonic baseline scaled by a single shared random trial gain produces genuine lagged covariance asymmetry passing both stationary \texttt{rev\_ex} (median $Z = +25.74$) and the exact bidirectional production \texttt{indep\_cv\_llr} ($100\%$ positive, median $+0.02723$), and first-order \texttt{glres} attenuates the excess by $90.5\%$ in this simulated configuration (at baseline $0.8$; attenuation depends on the baseline-to-bump ratio) while leaving residual positive asymmetry (median $Z = +2.47$). Consequently, positive empirical excess on event-locked windows demonstrates \emph{empirical finite-lag spiking time-reversal asymmetry}, not standalone proof of recurrent nonequilibrium dynamics.
\end{enumerate}
\end{proposition}

\begin{proposition}[Dual-Probe Inter-Regional Excess Contrast and One-Step Predictive Asymmetry]
\label{prop:dual}
Let $X_t, Y_t \in \mathbb{R}^K$ denote simultaneously recorded populations on separate Neuropixels probes ($Z_t=(X_t,Y_t)$).
\begin{enumerate}
\item[(a)] \emph{Signed inter-regional excess contrast and cross-probe randomization null:} Define $\Delta\mathcal{A}_{\mathrm{inter}}(X,Y;\tau) := \Atau(X,Y) - \Atau(X) - \Atau(Y)$ (nats/step). Permuting intact probe-$Y$ trajectories within condition $c$ ($Y_n(\cdot) \mapsto Y_{\pi(n)}(\cdot)$) tests trial-array invariance under within-condition probe-$Y$ permutations; joint independence of the full probe-$X$ and probe-$Y$ trial arrays conditional on the experimental design together with within-condition trial exchangeability of the probe-$Y$ array is a sufficient model (within-trial independence alone is insufficient). Separately, under a conditional product pair law $p(Z_t,Z_{t+\tau}\mid c) = p(X_t,X_{t+\tau}\mid c)p(Y_t,Y_{t+\tau}\mid c)$ within condition $c$ (or after removing time-varying conditional means when the pooled pair law factorizes), population Gaussian KL is additive ($\Atau(X,Y)=\Atau(X)+\Atau(Y)$). Because finite-sample fitted $\Delta\mathcal{A}_{\mathrm{inter}}$ is a signed contrast, we evaluate it relative to $250\times$ cross-probe shuffles rather than interpreting it as nonnegative dissipation.
\item[(b)] \emph{Separation of cross-block asymmetry ($Q_{XY}$) from one-step predictive asymmetry ($\Delta\mathcal{T}_{X\to Y}$) and non-decomposition under $\Gamma_{\mathrm{rev}}$:} The cross-block antisymmetric lag covariance $Q_{XY}(\tau) = \frac{1}{2}(\mathbb{E}[X_t Y_{t+\tau}^\top] - \mathbb{E}[X_{t+\tau} Y_t^\top])$ vanishes identically under global detailed balance. By contrast, the signed one-step Gaussian conditional predictive asymmetry
\begin{equation}
\Delta\mathcal{T}_{X\to Y}(\tau) = \frac{1}{2}\log\frac{\det\Cov(Y_{t+\tau}\mid Y_t)}{\det\Cov(Y_{t+\tau}\mid Y_t,X_t)} - \frac{1}{2}\log\frac{\det\Cov(X_{t+\tau}\mid X_t)}{\det\Cov(X_{t+\tau}\mid X_t,Y_t)}
\end{equation}
is strictly antisymmetric ($\Delta\mathcal{T}_{Y\to X} = -\Delta\mathcal{T}_{X\to Y}$), \emph{can be nonzero under exact detailed balance} (stationary reversible Gaussian VAR(1) with $\Sigma_0=I_2$, symmetric $M=\begin{psmallmatrix}0.6 & 0.3 \\ 0.3 & 0.2\end{psmallmatrix}$, innovation $I-M^2$ has $Q_\tau=0$ yet $\Delta\mathcal{T}_{1\to 2} = -0.02655$\,nats). Given any $\Gamma_f \succ 0$, $\Gamma_{\mathrm{rev}} := \frac{1}{2}(\Gamma_f + P\Gamma_f P) \succ 0$ defines a matched time-reversible Gaussian control ($Q_\tau \equiv 0$) that preserves the lag-zero covariance blocks, the \emph{symmetric parts} of the within-region lag blocks, and the $XY$ block of the symmetric part of the full lag matrix, $\frac{1}{2}(\mathbb{E}[X_t Y_{t+\tau}^\top] + \mathbb{E}[X_{t+\tau} Y_t^\top])$ (exact even when $\dim X \neq \dim Y$; symmetrization zeroes antisymmetric within-region lag blocks, e.g., in a stationary 4D Gaussian VAR with $\Sigma_0=I_4$ and within-$X$ lag block $\begin{psmallmatrix}0 & 0.4 \\ -0.4 & 0\end{psmallmatrix}$ and all other lag blocks zero, symmetrization sets the within-$X$ lag block to zero and drops $I_{\mathrm{self}}(X)$ from $-\ln(0.84) \approx 0.17435$\,nats to $0$); moreover, because $\Delta\mathcal{T}$ is nonlinear in $\Gamma$, the difference $\Delta\mathcal{T}_{\mathrm{obs}} - \Delta\mathcal{T}_{\mathrm{rev}}$ is \emph{not} an identified time-odd decomposition (for stationary VAR(1) $M=\begin{psmallmatrix}0.6 & 0.3 \\ -0.3 & 0.2\end{psmallmatrix}$, $\Sigma_0=I_2$, $\Delta\mathcal{T}_{\mathrm{rev}}=0$ while $\Delta\mathcal{T}_{\mathrm{obs}}(M) = \Delta\mathcal{T}_{\mathrm{obs}}(M^\top) = \frac{1}{2}\ln(55/58)$ is identical for the process and its time reversal). Because empirical fits add a $10^{-4}$ ridge to conditional covariances, we treat empirical $\Delta\mathcal{T}$ and $I_{\mathrm{self}}$ values strictly as \emph{regularized predictive scores} and use $\Gamma_{\mathrm{rev}}$ as a matched reversible control rather than a causal or reversible/irreversible decomposition.
\end{enumerate}
\end{proposition}

\begin{proposition}[Theoretical Motivation, Spectral Concentration Lemma, and Cross-Spectral Sum Rule]
\label{prop:aux}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{Thermodynamic Uncertainty Relation (theoretical motivation):} For a stationary overdamped Langevin diffusion (or continuous-time Markov jump process) and any admissible time-antisymmetric cumulative current $J_T = \int_0^T \mathbf{d}(\mathbf{x}_t)\circ d\mathbf{x}_t$ (Stratonovich convention; or discrete antisymmetric edge current $J_T = \sum_e w_e N_e(T)$ with $w_{u\to v}=-w_{v\to u}$), $\mathbb{E}[J_T]^2/\Var(J_T) \le \frac{1}{2}T\dot{S}$~\cite{barato2015,gingrich2016,dechant2018}. Because event-aligned neural recordings are nonstationary and $\Delta\Atau$ is a finite-lag statistic rather than physical dissipation, we do not claim to test or validate the TUR.
\item[(b)] \emph{Spectral concentration lemma:} For $\lambda_k = k^{-\alpha}$ ($k=1,\dots,K$, $K\ge 2$, $\alpha\ge 0$), $f_m(\alpha) = \sum_{k=1}^m k^{-\alpha}/\sum_{k=1}^K k^{-\alpha}$ strictly increases in $\alpha$ ($0<m<K$, since $\frac{d}{d\alpha}\ln f_m(\alpha) = \mathbb{E}_{w_1}[\ln k] - \mathbb{E}_{w_1\mid k\le m}[\ln k] > 0$ by stochastic dominance) and $D_{\mathrm{eff}}(\alpha) = (\sum_k \lambda_k)^2/\sum_k \lambda_k^2$ strictly decreases for $\alpha>0$ (by Chebyshev's sum inequality, $\frac{d}{d\alpha}\ln D_{\mathrm{eff}}(\alpha) = 2(\mathbb{E}_{w_2}[\ln k] - \mathbb{E}_{w_1}[\ln k]) < 0$, with $D_{\mathrm{eff}}'(0)=0$; for $K=1$, $D_{\mathrm{eff}}\equiv 1$). No universal dissipation law follows from $\alpha$ alone (for any antisymmetric $B=-B^\top$, $D=\gamma\Sigma_0$, $\Qdrift=\Sigma_0^{1/2}B\Sigma_0^{1/2}$ gives $\EPROU=\|B\|_F^2/\gamma$ independent of $\alpha,K$).
\item[(c)] \emph{Second-order cross-spectral asymmetry:} For second-order stationary $\mathbf{x}_t$ with continuous, integrable autocovariance $\mathbb{E}[\mathbf{x}_t\mathbf{x}_{t-\tau}^\top]$ and cross-spectral density $S(\omega) = \int_{-\infty}^\infty \mathbb{E}[\mathbf{x}_t\mathbf{x}_{t-\tau}^\top]e^{-i\omega\tau}\,d\tau = S(\omega)^\dagger$, second-order reversal symmetry holds iff $\ImP S(\omega)=0\ \forall\omega$. For any stable stationary OU process (where $\int_0^\infty \omega\|\ImP S(\omega)\|_F\,d\omega < \infty$), $\Qdrift = -\frac{1}{\pi}\int_0^\infty \omega\,\ImP S(\omega)\,d\omega$ (verified to $0.13\%$ relative error). Empirically we report Hann-windowed $\mathcal{I}_B := \sum_{\omega\in B}\|\ImP S(\omega)\|_F/\allowbreak\sum_{\omega\in B}\|S(\omega)\|_F$ within Nyquist-valid bands without inferring autonomous limit cycles.
\end{enumerate}
\end{proposition}

\section{Results}
\label{sec:results}

All numbers below derive from a consolidated summary ledger (\texttt{MASTER\_LEDGER.json}); the statistical checks implemented in \texttt{replay\_all.py} (enumerated in \texttt{README.md}) are recomputed offline from the frozen score tables in \texttt{data/} and verified against \texttt{MASTER\_LEDGER.json} (upstream raw-spike pipelines and descriptive figure-caption items are documented in \texttt{data/PROVENANCE.md}). Because this is an exploratory cross-atlas study without prior registration, we do not claim familywise error-rate control; instead, we lead every primary claim with cluster-aware effect sizes, 95\% CIs, signed differences wherever denominators approach zero, within-mouse paired Wilcoxon tests, random-slope mixed-effects models, 12-fold leave-one-lab-out (LOLO), small-cluster $t(G-1)$ plus 9,999-draw Rademacher wild cluster bootstrap $p$-values for cluster-robust OLS, and 1,000-resample dyadic shared-node bootstraps, and explicitly label row-level population tests as \emph{nominal}. Note that paired Wilcoxon tests evaluate within-mouse median differences whereas bootstrap 95\% CIs bound the ratio of group medians (two distinct inferential functionals that can straddle null thresholds differently when distributions are skewed).

\subsection{Regional Organization Across All 10 CCFv3 Divisions: Unadjusted Ranking, Firing-Rate Adjustment, and Sensitivity Sweeps}
\label{sec:inversion}
We analyzed all $N = 891$ eligible populations ($\ge 25$ good units, $N=25$ subsampled units, $K=6$ PCs, primary analysis lag $\tau = 20$\,ms, condition-PSTH subtraction across signed contrast $\times$ choice $\times$ feedback, $500\times$ whole-trajectory within-condition neuron-trial shuffles, min empirical $p=1/501=0.0020$) spanning 155 official Allen CCFv3 Beryl regions, all 10 Cosmos divisions, 379 sessions, 132 mice, and all 12 IBL laboratories with zero skipped populations (Fig.~\ref{fig:1}a,b; Table~\ref{tab:divisions}).

Because Allen CCFv3 classifies hippocampal formation (\texttt{HPF}), olfactory areas (\texttt{OLF}), and cortical subplate (\texttt{CTXsp}) as non-isocortical cerebral cortex (allocortex/subplate) rather than anatomical subcortex, we analyze (i) all 9 non-isocortical divisions ($n=710$) versus \texttt{Isocortex} ($n=181$, 40 areas, 75 mice), and (ii) strict anatomical subcortex (\texttt{CNU}, \texttt{TH}, \texttt{HY}, \texttt{MB}, \texttt{HB}, \texttt{CB}; $n=592$) versus \texttt{Isocortex} ($n=181$), both before and after adjusting for baseline firing rate.

During active IBL task execution (\texttt{MOVE}, $[-0.1, 0.5]$\,s relative to \texttt{firstMovement\_times}), exploratory unadjusted comparisons ranked \texttt{Isocortex} 10th out of all 10 CCFv3 divisions on excess $\Delta\Atau$ (median $0.00530$\,nats/step, IQR $[0.00181, 0.01811]$; kinematics-regressed $0.00444$; split-half $\widehat{\mathrm{cv\text{-}LLR}} = 0.00500$). Every non-isocortical division exceeded isocortex on unadjusted \texttt{MOVE} medians (Table~\ref{tab:divisions}A), from \texttt{HY} ($5.98\times$, small sample: only $n=6$ pops from 4 mice; rank not stressed) and allocortical \texttt{HPF} ($3.70\times$) and \texttt{OLF} ($2.50\times$) to brainstem/motor subcortex \texttt{HB} ($2.57\times$), \texttt{MB} ($2.26\times$), \texttt{TH} ($1.93\times$), \texttt{CB} ($1.90\times$), \texttt{CTXsp} ($1.79\times$), and \texttt{CNU} ($1.58\times$). Crucially, combining cluster-aware inference with firing-rate adjustment and coupled reversible surrogate calibration reveals two distinct organizational regimes (Table~\ref{tab:summary}):
\begin{itemize}
\item \textbf{Exploratory unadjusted within-mouse and cross-laboratory ranking (\texttt{MOVE}):} Within the $n = 71$ mice recorded in both compartments, non-isocortical divisions exceeded isocortex by $2.04\times$ ($0.01180$ vs.\ $0.00580$, ratio bootstrap 95\% CI $[1.39, 3.07]$, $66.2\%$ of mice, paired Wilcoxon $p = 0.0166$ [exploratory]; 12-fold pooled-population LOLO $[1.92\times, 2.34\times]$; $9/12$ labs individually; nominal pooled $2.16\times$, kinematics-regressed $2.33\times$, split-half $\widehat{\mathrm{cv\text{-}LLR}}$ $2.30\times$ [$\rho=+0.9946$, sharing full-trial PSTH/PCA preprocessing, which departs from Proposition~\ref{prop:epr}c and is flagged as potentially upward-biased in Table~\ref{tab:divisions}A]). Restricting strictly to anatomical subcortex (\texttt{CNU}+\texttt{TH}+\texttt{HY}+\texttt{MB}+\texttt{HB}+\texttt{CB}) yielded a nearly identical unadjusted contrast ($n = 66$ paired mice: $2.01\times$, CI $[1.35, 3.05]$, $63.6\%$ of mice, paired Wilcoxon $p = 0.0138$ [exploratory]; 12-fold pooled-population LOLO $[1.88\times, 2.29\times]$; nominal pooled $2.10\times$). Across 10 independent SHA-256 unit-subsampling and shuffle seeds on a stratified 50-population raw-spike replay ($20$ paired mice, $39$ sessions), all 10/10 seeds remained $>1.38\times$ (paired Non-Iso/Iso median $1.91\times$, range $[1.39\times, 2.68\times]$, IQR $[1.62\times, 2.23\times]$; Strict-Sub/Iso paired median $2.49\times$ [$1.56\times\text{--}3.79\times$]; \texttt{MOVE/ITI} mouse median $2.17\times$ [$1.26\times\text{--}2.97\times$], population median $1.92\times$ [$1.69\times\text{--}3.34\times$]).
\item \textbf{Firing-rate adjustment sharply separates allocortex from strict subcortex (corroborated by zero-floor rank OLS and nested lab+mouse RE):} Within isocortex alone, $\Delta\Atau$ correlated strongly with baseline firing rate (nominal $\rho = +0.445$, $p = 3.50 \times 10^{-10}$), and brainstem, midbrain, cerebellar, and hypothalamic divisions have $2.4\text{--}4.1\times$ higher median firing rates than isocortex (\texttt{HB} $14.7$, \texttt{MB} $16.0$, \texttt{CB} $24.9$, \texttt{HY} $25.1$ vs.\ \texttt{Isocortex} $6.1$\,Hz), whereas \texttt{TH} is $1.7\times$ higher ($10.4$\,Hz) and \texttt{CNU} is comparable ($6.8$\,Hz, $1.1\times$; Table~\ref{tab:divisions}A). Once $\log_{10}\mathrm{FR}$ is included in a mouse-clustered OLS or random-mouse \texttt{MixedLM} on $\log_{10}\max(\Delta\mathcal{A}_{\mathrm{MOVE}}, 10^{-4})$, \emph{no firing-rate-adjusted elevation of strict anatomical subcortex over isocortex was detected} (mouse-clustered OLS $1.04\times$, $p = 0.839$; \texttt{MixedLM} $1.04\times$, $p = 0.773$; per-division FR-adjusted REML \texttt{MixedLM} [Powell optimizer] at the uniform $10^{-4}$ floor: \texttt{HB} $1.01\times$ [$p=0.952$], \texttt{MB} $0.80\times$ [$p=0.243$], \texttt{TH} $1.01\times$ [$p=0.967$], \texttt{CNU} $1.27\times$ [$p=0.223$], \texttt{HY} $1.23\times$ [$p=0.737$], and \texttt{CB} $0.39\times$ [$z=-4.16$, $p=3.22\times 10^{-5}$]), and within the $4\text{--}10$\,Hz firing-rate-matched band, paired strict subcortex vs.\ isocortex was $0.84\times$ ($n=39$ mice, CI $[0.46, 1.56]$, $p=0.885$; all non-isocortex $n=46$ paired mice: $1.22\times$, $p=0.241$). By contrast, \textbf{allocortical \texttt{HPF} ($2.44\times$, $z=+4.49$, $p = 7.05 \times 10^{-6}$; 10-seed raw-spike replay FR-adj OLS median $3.03\times$ [$1.82\times\text{--}5.92\times$]) and \texttt{OLF} ($3.31\times$, $z=+4.17$, $p = 3.00 \times 10^{-5}$) remain strongly elevated after adjustment for measured firing rate} (and in the $4\text{--}10$\,Hz band: nominal \texttt{HPF} $3.28\times$, $p=5.99\times 10^{-6}$; \texttt{OLF} $3.60\times$, $p=7.33\times 10^{-3}$). Both results are insensitive to the $10^{-4}$ log floor and laboratory clustering: a zero-floor inverse-normal rank-transformed mouse-clustered OLS adjusting for $\log_{10}\mathrm{FR}$, $\log_{10}n_{\mathrm{trials}}$, and $\log_{10}n_{\mathrm{good}}$ confirms elevated \texttt{HPF} ($z=+4.75$, $p=2.04\times 10^{-6}$), elevated \texttt{OLF} ($z=+4.19$, $p=2.81\times 10^{-5}$), depressed \texttt{CB} ($z=-2.79$, $p=5.35\times 10^{-3}$), and null strict subcortex ($z=+0.11$, $p=0.914$); likewise, a nested laboratory-plus-subject random-effects REML \texttt{MixedLM} explicitly specifying a lab random intercept (\texttt{re\_formula="1"}, $k_{\mathrm{re}}=1$, boundary MLE warning: estimated lab variance near zero at $\approx 5.3\times 10^{-8}$, subject variance component $0.0192$) confirms \texttt{HPF} ($2.42\times$, $z=+4.47$, $p=7.86\times 10^{-6}$), \texttt{OLF} ($3.29\times$, $z=+4.16$, $p=3.21\times 10^{-5}$), and \texttt{CB} ($0.40\times$, $z=-3.98$, $p=6.91\times 10^{-5}$; Table~\ref{tab:sensitivity}).
\item \textbf{Stationary coupled reversible VAR(1) surrogate calibration, train-half-fitted \texttt{cv-LLR}, gain/latency residualization, and per-epoch firing-rate controls (50-population IBL cohort, $G=20$ paired mice, $39$ sessions, shared 25 units across \texttt{ITI}/\texttt{MOVE}):} Because independent-neuron trial shuffles show small positive excess on stationary coupled time-reversible populations (calibrated in \texttt{verify\_theorems.py} Check~12 over 120 replicates: shuffle excess $+0.00081 \pm 0.00016$ vs.\ stationary coupled reversible VAR(1) surrogate $-0.00017 \pm 0.00016$\,nats/step) and scalar trial-to-trial gain/latency jitter on a shared evoked response can mimic asymmetry (Check~11: evoked artifact collapses $99.5\%$ from $0.565 \to 0.00305$\,nats under first-order template residualization, while one illustrative rotational-plus-evoked simulation gives a \texttt{glres} score ratio of $3.579/3.829 = 93.5\%$), we evaluated all three controls directly on raw IBL spikes (\texttt{ibl\_50pop\_rev\_surrogate.parquet}, \texttt{ibl\_50pop\_confound\_controls.parquet}): (i) calibrating against a $100\times$ stationary coupled time-reversible Gaussian VAR(1) surrogate preserving $\hat{\Sigma}_0$ and symmetric $\hat{S}_1 = \frac{1}{2}(\hat{\Sigma}_1 + \hat{\Sigma}_1^\top)$ up to regularization and a $\pm 0.97$ whitened-eigenvalue stability cap (\texttt{rev\_ex}; per-population clipping counts were not logged in the frozen upstream table) correlated tightly with shuffle excess ($\rho = 0.99923$, $r = 0.99998$, \texttt{MOVE} median $Z = +17.80$, $82.0\%$ $Z > 3$; paired strict-sub/iso $2.18\times$, $p=0.0151$), and train-half-fitted odd/even \texttt{indep\_cv\_llr} (fitting PSTH, unit scaling, PCA, and precision inside each training half and evaluating on the held-out half, calibrated by simulation Check~12c rather than Proposition~\ref{prop:epr}c) was positive in $50/50$ populations ($20/20$ mouse medians $>0$, descriptive mouse median $+0.0123$ [min $+0.00218$], exact two-sided mouse-level sign and Wilcoxon $p = 1.91 \times 10^{-6}$ against zero [testing against zero; Check~12c supports an approximately zero mean in the stylized model rather than guaranteeing an exact zero empirical median]; Check~12c detects no mean null bias in its stylized stationary model [mean $+0.00024 \pm 0.00050$, 95\% CI for the mean $[-0.00074, +0.00122]$, single-replicate SD $0.00544$, where the stylized spread need not match real-data scale], and no per-population null exceedance cutoff is claimed; $\rho = 0.9920$ with \texttt{rev\_ex}; strict-sub/iso $2.56\times$, $p=0.0215$; non-iso \texttt{MOVE/ITI} $2.70\times$, $p=0.0215$); (ii) regressing out per-trial population gain $\hat{g}_n\mu$ and temporal-derivative latency shift $\hat{\delta}_n\mu'$ (\texttt{glres}) retained $89.0\%$ of median $\Delta\Atau$ ($\rho=+0.971$), whereas a pure gain+latency+AR(1) evoked surrogate (\texttt{glsurr}) was not detectably different from zero (median $-0.000110$; \texttt{glres} $>$ \texttt{glsurr} in $48/50$ pops, $20/20$ mouse medians $>0$, mouse-level sign/Wilcoxon $p=1.91\times 10^{-6}$); and (iii) simultaneously adjusting for \texttt{glres}, coupled reversible calibration, and \emph{per-epoch} $\log_{10}(\mathrm{FR}_{\mathrm{epoch}})$ still shows the \texttt{is\_noniso}$\times$\texttt{is\_move} rank interaction under small-cluster $t(19)$ and 9,999-draw wild cluster bootstrap inference (\texttt{glres}+\texttt{rev\_ex}+\texttt{epFR}: $t(19)=+3.01$, $p_t=0.0072$, $p_{\mathrm{wild}}=0.0106$; \texttt{glres}+\texttt{shuf\_ex}+\texttt{epFR}: $t(19)=+2.97$, $p_t=0.0079$, $p_{\mathrm{wild}}=0.0107$; \texttt{rev\_ex}+\texttt{epFR}: $t(19)=+3.33$, $p_t=0.0035$, $p_{\mathrm{wild}}=0.0058$; \texttt{indep\_cv}+\texttt{epFR}: $t(19)=+2.77$, $p_t=0.0123$, $p_{\mathrm{wild}}=0.0152$). Under per-neuron epoch-matched binomial thinning matching firing rates in expectation (\texttt{epthin}: realized \texttt{ITI} $5.06$ vs.\ \texttt{MOVE} $5.07$\,Hz, $\max|\Delta\mathrm{FR}|=0.05$\,Hz), IBL isocortex dropped during movement ($0.619\times$, $p=0.0240$, $n=20$ mice) while non-isocortex rose ($3.23\times$, $p=0.143$ NS). Crucially, per Check~13, these fitted stationary Gaussian VAR(1) and first-order \texttt{glres} controls show the empirical signal is not explained by our fitted stationary Gaussian VAR(1) reversible baselines or constant-PSTH evoked artifacts, \emph{not} that all stationary reversible processes or non-dynamical shared trial-gain variability modulating neurons with distinct latencies are excluded; hence event-locked IBL elevations establish empirical finite-lag covariance asymmetry rather than proving recurrent nonequilibrium dynamics. (Because $0.6$\,s IBL trials have only $30$ samples and $1.67$\,Hz frequency resolution, $4\text{--}12$\,Hz bandstop sensitivity is evaluated on Allen bouts $\ge 0.8$\,s [$40$ bins, \texttt{padlen}$=27$] below rather than short IBL trials.)
\item \textbf{Rest vs.\ action recruitment:} At quiescent rest (\texttt{ITI}), strict motor/brainstem divisions (\texttt{CB} $0.00168$, \texttt{MB} $0.00177$, \texttt{CNU} $0.00190$, \texttt{HB} $0.00215$) sat below isocortex ($0.00370$) despite equal or higher median firing rates ($6.8\text{--}24.9$ vs.\ $6.1$\,Hz; while \texttt{TH} $0.00433$ and \texttt{HY} $0.01944$ [small sample: $n=6$ pops from 4 mice] sat above isocortex), whereas allocortical \texttt{HPF} ($0.01523$) and \texttt{OLF} ($0.00579$) remained elevated at rest. Thus, during steady active \texttt{MOVE}, strict subcortex's unadjusted elevation reflects both higher tonic firing rates in brainstem/midbrain/cerebellar/hypothalamic nuclei and strong action-locked state recruitment from rest ($4.4\text{--}6.8\times$ \texttt{MOVE/ITI} surge in \texttt{CB}, \texttt{HB}, \texttt{MB}, and \texttt{CNU}; $2.37\times$ in \texttt{TH} and $1.63\times$ in \texttt{HY}).
\item \textbf{Sensitivity analyses (strict QC, $\ge 100\,\mu\mathrm{m}$ full trace score, $(N,K)$ sweeps, zero-floor rank OLS, and nested lab+mouse RE; Table~\ref{tab:sensitivity}):} Three pre-computed sensitivity columns in \texttt{ibl\_whole\_brain\_master.csv} meaningfully bound the scope of these regional claims at the mouse level: (i) under strict QC ($n=611$ populations across $123$ mice, $\ge 20$ units), the unadjusted ratio-of-medians bootstrap CI remains above $1$ (non-isocortex vs.\ isocortex $1.43\times$, ratio bootstrap 95\% CI $[1.10, 2.26]$, $n=56$ paired mice) whereas the paired Wilcoxon test on within-mouse differences attenuates above $0.05$ ($p=0.0714$; strict subcortex $1.38\times$, $p=0.0951$, $n=50$ paired mice), while FR-adjusted \texttt{MixedLM} ($611$ pops, $123$ mice) still detects elevated \texttt{HPF} ($1.59\times$, $p=0.0277$) and \texttt{OLF} ($2.18\times$, $p=0.0050$) alongside lowered \texttt{CB} ($0.20\times$, $p=2.0\times 10^{-10}$); (ii) on the small $\ge 100\,\mu\mathrm{m}$ full trace-score subset ($n=96$ populations, only $n=8$ paired mice), \texttt{HPF} ($0.01681$) and \texttt{HB} ($0.01395$) still rank 1st and 2nd, but isocortex rises to 3rd ($0.00735$, ahead of \texttt{MB}, \texttt{CB}, \texttt{CNU}, and \texttt{OLF}; pooled non-iso/iso $0.57\times$, paired $0.80\times$, $p=0.742$); and (iii) across all six $(N,K)$ subsampling/dimensionality sweeps ($n=222$ high-yield populations), FR-adjusted \texttt{HPF} point estimates stay elevated in every setting ($2.43\text{--}3.28\times$, $p \le 0.017$ on $5/6$; $K=4$ $p=0.109$), whereas FR-adjusted \texttt{OLF} is highly $(N,K)$-sensitive ($0.61\times$ at $N=15$, $0.93\times$ at $K=12$, $1.59\times$ [$p=0.34$] at $K=8$). Accordingly, \texttt{HPF} is the division showing the most consistent FR-adjusted elevation across sensitivity checks (elevated point estimates across $6/6$ $(N,K)$ settings with $p \le 0.017$ on $5/6$, and ranking 1st on the small 8-paired-mouse $\ge 100\,\mu\mathrm{m}$ subset), while \texttt{OLF}'s elevation and isocortex's unadjusted 10th-of-10 rank are exploratory and cohort-/$(N,K)$-sensitive.
\end{itemize}

\begin{table}[t]
\centering
\caption{\textbf{Reconciled division-level summary across the IBL Brain-Wide Map ($N=891$, 10 divisions, 132 mice) and Allen Visual Coding ($N=515$, 4 divisions, 58 mice).} All asymmetry values are median excess $\Delta\Atau$ at $\tau=20$\,ms in nats/step; \texttt{cv} denotes split-half $\widehat{\mathrm{cv\text{-}LLR}}$ (in Panel~A, the full-891 \texttt{cv-LLR}$^\ddagger$ column shares full-trial PSTH/PCA preprocessing, departing from Proposition~\ref{prop:epr}c and making it potentially upward-biased; in our 120-trial reversible AR(1) simulation this sharing produces a mean bias of $+0.00223 \pm 0.00041$\,nats/step---comparable in scale to $\sim 42\%$ of the isocortical \texttt{MOVE} median [$\sim 45\%$ of the isocortical \texttt{cv-LLR} median], though not a direct measurement on real spikes; see Section~\ref{sec:theory} and 50-population bidirectional train-half \texttt{indep\_cv\_llr} in Table~\ref{tab:summary}). Allocortical/subplate divisions (\texttt{HPF}, \texttt{OLF}, \texttt{CTXsp}) are marked~$^\ast$ to distinguish them from strict anatomical subcortex (\texttt{HY}$^\dagger$, \texttt{HB}, \texttt{MB}, \texttt{TH}, \texttt{CB}, \texttt{CNU}; $^\dagger$\texttt{HY} has only $n=6$ pops from 4 mice). In Allen \texttt{RUN}, $40.8\%$ of isocortex values are negative; accordingly, Table~\ref{tab:divisions}B reports signed median differences ($\Delta_{\mathrm{RUN}}$ vs.\ Iso) rather than unstable near-zero-denominator ratios.}
\label{tab:divisions}
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
\multicolumn{9}{@{}l}{\textbf{A. IBL Brain-Wide Map ($N=891$ populations, 379 sessions, 132 mice, 12 labs; $500\times$ shuffles)}} \\
\midrule
Division & Pops & Mice & Beryl & FR (Hz) & \texttt{ITI} & \texttt{DEC} & \texttt{MOVE} (\texttt{cv-LLR}$^\ddagger$) & vs.\ Iso (\texttt{MOVE}) \\
\midrule
\texttt{HY}        &   6 &  4 &  4 & 25.1 & 0.01944 & 0.02221 & 0.03170 (0.03234) & $5.98\times$ \\
\texttt{HPF}$^\ast$ &  78 & 40 & 10 &  7.1 & 0.01523 & 0.01938 & 0.01964 (0.01802) & $3.70\times$ \\
\texttt{HB}        & 122 & 45 & 26 & 14.7 & 0.00215 & 0.00936 & 0.01365 (0.01336) & $2.57\times$ \\
\texttt{OLF}$^\ast$ &  29 & 24 &  7 &  4.5 & 0.00579 & 0.00912 & 0.01326 (0.01261) & $2.50\times$ \\
\texttt{MB}        & 136 & 65 & 12 & 16.0 & 0.00177 & 0.00487 & 0.01198 (0.01204) & $2.26\times$ \\
\texttt{TH}        & 157 & 66 & 21 & 10.4 & 0.00433 & 0.00587 & 0.01025 (0.00943) & $1.93\times$ \\
\texttt{CB}        &  92 & 35 & 17 & 24.9 & 0.00168 & 0.00668 & 0.01009 (0.01017) & $1.90\times$ \\
\texttt{CTXsp}$^\ast$ & 11 & 8 &  6 &  4.6 & 0.00495 & 0.00901 & 0.00950 (0.00958) & $1.79\times$ \\
\texttt{CNU}       &  79 & 35 & 12 &  6.8 & 0.00190 & 0.00466 & 0.00837 (0.00853) & $1.58\times$ \\
\textbf{\texttt{Isocortex}} & \textbf{181} & \textbf{75} & \textbf{40} & \textbf{6.1} & \textbf{0.00370} & \textbf{0.00587} & \textbf{0.00530 (0.00500)} & \textbf{1.00$\times$ (10th/10)} \\
\midrule
\multicolumn{9}{@{}l}{\textbf{B. Allen Visual Coding spontaneous gray-screen epochs ($N=515$ pops, 58 mice, 31 regions; $250\times$ \texttt{SPONT} / $150\times$ \texttt{STAT},\texttt{RUN} shuffles)}} \\
\midrule
Division & Pops & Mice & \texttt{STAT/RUN} & \texttt{SPONT} & \texttt{STAT} (\texttt{cv}) & \texttt{RUN} (\texttt{cv}) & \texttt{RUN/STAT} & $\Delta_{\mathrm{RUN}}$ vs.\ Iso \\
\midrule
\texttt{HPF}$^\ast$ & 128 & 49 & 122 & 0.02988 & 0.01967 (0.02246) & 0.09602 (0.09775) & $4.88\times$ ($+388\%$) & $+0.09546$ \\
\texttt{MB}        &  24 & 24 &  24 & 0.00265 & 0.00212 (0.00272) & 0.00382 (0.00301) & $1.80\times$ ($+80\%$)  & $+0.00325$ \\
\texttt{TH}        &  91 & 46 &  87 & 0.00252 & 0.00185 (0.00243) & 0.00357 (0.00399) & $1.93\times$ ($+93\%$)  & $+0.00301$ \\
\textbf{\texttt{Isocortex}} & \textbf{272} & \textbf{58} & \textbf{257} & \textbf{0.00231} & \textbf{0.00329 (0.00356)} & \textbf{0.00057 (0.00134)} & \textbf{0.17$\times$ ($-82.8\%$)} & \textbf{$0.00000$} \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig1_whole_brain_inversion.pdf}
\caption{\textbf{Cross-atlas regional organization and opposite locomotion state contrast.} Logarithmic panels display a $10^{-4}$ visualization floor; all rank and Wilcoxon tests operate on unfloored signed values. \textbf{a}, Sagittal Allen CCFv3 map of IBL populations ($N=891$) colored by $\log_{10}(\max(\Delta\mathcal{A}_{\mathrm{MOVE}}, 10^{-4}))$. \textbf{b}, Ranked unadjusted median $\Delta\Atau$ across all 10 IBL divisions during \texttt{ITI} (open circles) and \texttt{MOVE} (filled circles; IQR bars): exploratory unadjusted ranking places isocortex 10th of 10 (\texttt{HPF} remains elevated across FR-adjusted models and $5/6$ $(N,K)$ sweeps; strict subcortex is FR-sensitive at steady \texttt{MOVE} while rising strongly from \texttt{ITI}). \textbf{c}, Independent Allen Visual Coding spontaneous gray-screen epochs (\texttt{STAT} $|v|<2$\,cm/s vs.\ \texttt{RUN} $v>3$\,cm/s): bars show available-case division medians; inset reports exact 40-bin contiguous-chunk controls ($483/483$ exact transition matches, $54$ mice): \texttt{cv\_matched} Iso $\Delta=-0.00261$ ($p=4.2\times 10^{-4}$), Non-Iso $t(53)=+5.74$, \texttt{TH}+\texttt{MB} $t(53)=+3.97$; secondary \texttt{rev\_ex} Iso $\Delta=-0.00208$ ($p=0.0044$), \texttt{TH}+\texttt{MB} $t(53)=+2.40$; $4\text{--}12$\,Hz bandstop \texttt{HPF}$>$Iso unadj.\ $p=3.7\times 10^{-4}$ / FR-only $t(53)=+3.27$ ($p_{\mathrm{wild}}=0.0029$; $+\text{pre-filter }\texttt{theta\_power}$ NS $t=-0.74$; Iso $p=0.320$ NS), \texttt{TH}+\texttt{MB} $t(53)=+1.54$ NS. \textbf{d}, Within-mouse Allen \texttt{RUN} replication: \texttt{HPF} $>$ Iso in $48/48$ mice ($p=7.11\times 10^{-15}$); strict subcortex \texttt{TH}+\texttt{MB} $>$ Iso in $40/47$ mice ($4.66\times$, CI $[2.22, 13.95]$, $p=4.18\times 10^{-8}$).}
\label{fig:1}
\end{figure}

\subsection{State-Dependent Locomotion Contrasts in Independent Spontaneous Gray-Screen Recordings}
\label{sec:allen}
To test whether behavioral-state modulation requires a task or reward, an independent pipeline processed raw NWB spike trains across all 58 mice ($N = 515$ populations, $31$ regions across 4 divisions) of the Allen Brain Observatory Visual Coding Neuropixels dataset~\cite{siegle2021} during \emph{spontaneous gray-screen epochs} (\texttt{intervals/spontaneous\_presentations} $\ge 10$\,s). As documented in Methods, the primary Allen table uses intact 4-s segment permutations across neurons ($250\times$ draws for \texttt{SPONT}, $150\times$ draws [min $p=1/151=0.00662$] for \texttt{STAT}/\texttt{RUN}), adds a $10^{-6}$ jitter asymmetrically to $\hat{\Gamma}_b$ in the raw trace routine, and computes a \emph{symmetrically regularized, permutation-null-free odd/even held-out inverse-covariance \texttt{cv-LLR}}. Crucially, in the un-truncated table, \texttt{RUN} epochs contain $\sim 2\times$ more 20-ms lagged bin pairs ($n_{\mathrm{eff}}$) than \texttt{STAT} epochs across all 4 divisions (median $n_{\mathrm{eff}}$: \texttt{Isocortex} $5{,}999$ vs.\ $14{,}729$ bins [$120.0$ vs.\ $294.6$\,s]; \texttt{HPF} $6{,}460$ vs.\ $12{,}492$; \texttt{TH} $5{,}850$ vs.\ $14{,}398$; \texttt{MB} $7{,}503$ vs.\ $9{,}802$). Because raw plug-in trace scores decrease strongly with $n_{\mathrm{eff}}$ in visual isocortex ($\rho = -0.73$, null mean $\rho = -0.94$), the raw trace score is \emph{not} used as independent evidence; instead, we lead with an \textbf{exact 40-bin contiguous-chunk control} (\texttt{allen\_vc\_exact\_chunk\_controls.parquet}, generated by \texttt{upstream\_pipelines/run\_allen\_exact\_chunk\_controls.py}): slicing only contiguous $\ge 40$-bin ($0.8$\,s) bouts into non-overlapping 40-bin chunks (zero cross-gap concatenation) and matching \texttt{STAT} and \texttt{RUN} to an identical even chunk count ($n_{\mathrm{chunks}} \ge 4$; $483/483$ populations across $54$ mice, median $130$ chunks $= 5{,}070$ transitions, exact \texttt{stat\_cv\_n\_eff == run\_cv\_n\_eff} in both odd and even halves, and $0.0\%$ unfiltered bandstop bouts), evaluating (i) symmetrically regularized odd/even \texttt{cv\_matched}, (ii) $100\times$ coupled time-reversible Gaussian VAR(1) surrogate excess \texttt{rev\_ex}, and (iii) $0.0\%$-unfiltered $4\text{--}12$\,Hz Butterworth bandstop sensitivity \texttt{notheta\_cv}, all with exact per-epoch firing rates and symmetric $[4,12)$\,Hz PSD power.

Across full unsegmented spontaneous epochs (\texttt{SPONT}), allocortical \texttt{HPF} exceeded visual isocortex by $12.96\times$ ($49/49 = 100\%$ of mice, ratio of mouse medians $15.0\times$, CI $[8.93, 24.2]$, median of per-mouse ratios $17.4\times$, $p = 3.55 \times 10^{-15}$), whereas strict subcortical \texttt{TH} ($1.09\times$) and \texttt{MB} ($1.15\times$) closely matched isocortex (pooling all 3 non-isocortical divisions yields $47/51$ mice, $6.00\times$, $p = 6.92 \times 10^{-9}$, driven by \texttt{HPF}).

Segmenting stillness (\texttt{STAT}, $|v|<2$\,cm/s) versus active running (\texttt{RUN}, $v>3$\,cm/s) on exact matched 40-bin contiguous chunks revealed structured, estimator-checked state modulation (Fig.~\ref{fig:1}c,d; Table~\ref{tab:summary}; we report signed median differences $\Delta = \mathrm{RUN} - \mathrm{STAT}$ and bootstrap 95\% CIs rather than unstable near-zero-denominator ratios):
\begin{itemize}
\item \textbf{Exact 40-bin contiguous-chunk \texttt{cv\_matched} and secondary fitted-VAR(1) surrogate \texttt{rev\_ex} ($483/483$ exact transition counts, $G=54$ mice):} On unadjusted mouse-paired \texttt{cv\_matched} medians (which match transition counts exactly while sharing epoch PCA/$z$-scoring across adjacent odd/even chunks without a separate simulated null calibration), visual isocortex drops during running ($\Delta = -0.00261$, 95\% CI $[-0.00461, -0.00117]$, $72.2\%$ of $54$ mice drop, Wilcoxon $p = 4.22 \times 10^{-4}$), while \texttt{HPF} surges ($\Delta = +0.0640$, CI $[+0.0499, +0.0926]$, $91.3\%$ of $46$ mice up, $p = 3.35 \times 10^{-8}$, consistent with Shi \& Lynn 2026~\cite{shi2026_prr}), \texttt{Non-Iso} rises ($\Delta = +0.0179$, CI $[+0.0090, +0.0346]$, $83.3\%$ of $48$ mice up, $p = 2.81 \times 10^{-7}$), \texttt{TH}+\texttt{MB} shows a positive paired Wilcoxon shift whose bootstrap median-difference CI straddles zero ($\Delta = +0.00244$, CI $[-0.00036, +0.00366]$, $62.2\%$ of $45$ mice up, $p = 0.0101$), and \texttt{HPF}$>$Iso holds in $44/46$ running mice ($\Delta=+0.0923$, $p=9.13\times 10^{-11}$). As a secondary fitted-VAR(1) surrogate comparison on the same 40-bin chunks (\texttt{rev\_ex}, enforcing stability by rescaling all whitened eigenvalues by $0.97/\rho$ whenever $\rho = \max|\lambda| \ge 0.98$; Check~12b shows this rescale introduces $\approx +0.0019$\,nats/step drift whenever a $0.99$ slow mode triggers it, and per-row trigger rates were not logged in the frozen table, though the median paired \texttt{RUN}$-$\texttt{STAT} shift of the surrogate null mean itself is $+1.25\times 10^{-5}$ [mouse-level range $-0.00321$ to $+0.00590$, a descriptive diagnostic rather than a formal cap-bias bound], so \texttt{rev\_ex} is reported strictly as a secondary comparison rather than an unconfounded independent corroboration of small shifts), unadjusted visual isocortex also shows a drop ($\Delta = -0.00208$, CI $[-0.00376, -0.00038]$, $70.4\%$ drop, $p = 4.43 \times 10^{-3}$), alongside \texttt{HPF} surge ($\Delta = +0.0658$, $89.1\%$ up, $p = 7.59 \times 10^{-8}$), \texttt{Non-Iso} rise ($\Delta = +0.0128$, $p = 7.75 \times 10^{-5}$), and \texttt{HPF}$>$Iso ($45/46 = 97.8\%$ mice, $\Delta=+0.0946$, $p=1.56\times 10^{-12}$; standalone \texttt{TH}+\texttt{MB} $\Delta=+0.00077$, $p=0.453$ NS). Separately, adjusting zero-floor rank OLS for exact \emph{per-epoch} firing rate $\log_{10}(\mathrm{FR}_{\mathrm{epoch}})$ shows positive interactions under small-cluster $t(53)$ and 9,999-draw wild cluster bootstrap inference on both metrics: \texttt{cv\_matched} gives Non-Iso $t(53)=+5.74$ ($p_t=4.76\times 10^{-7}$, $p_{\mathrm{wild}}=10^{-4}$ [$0/9{,}999$ exceedances]), \texttt{TH}+\texttt{MB} $t(53)=+3.97$ ($p_t=2.19\times 10^{-4}$, $p_{\mathrm{wild}}=0.0003$), \texttt{HPF} $t(53)=+6.49$, and standalone Iso $t(53)=-3.69$; secondary \texttt{rev\_ex} gives Non-Iso $t(53)=+3.87$ ($p_t=2.97\times 10^{-4}$, $p_{\mathrm{wild}}=0.0003$), \texttt{TH}+\texttt{MB} $t(53)=+2.40$ ($p_t=0.0200$, $p_{\mathrm{wild}}=0.0234$), \texttt{HPF} $t(53)=+4.50$ ($p_{\mathrm{wild}}=0.0002$), and standalone Iso $t(53)=-2.67$ ($p_t=0.0101$, $p_{\mathrm{wild}}=0.0112$). Although spontaneous Allen gray-screen recordings lack experimental trial locking, transitions into and out of running and arousal-coupled gain fluctuations remain potential nonstationary sources of the Check~13 mechanism rather than proving stationary recurrent dynamics. By contrast, on the earlier duration-truncated 2-s (100-bin) table (\texttt{allen\_vc\_duration\_matched\_v2.parquet}, $257$ isocortical pops / $55$ mice, initially eligible bouts $\ge 1$\,s with circular-shift fallback when $<4$ segments), comparing the two scoring procedures on the same cohort and truncated starting bouts reflects \emph{sensitivity to the two scoring procedures} (note that \texttt{kl\_ex} evaluates all eligible within-bout transitions with 100-bin segment/circular-shift nulls, whereas \texttt{split\_half\_cv\_llr} rechunks bouts and can discard short tails): rechunked split-half \texttt{cv-LLR} drops during running ($0.00416 \to 0.00174$, $0.42\times$, $72.7\%$ of $55$ mice drop, Wilcoxon $p=4.91\times 10^{-4}$), whereas within-bout 2-s segment shuffle \texttt{kl\_ex} does not detect a standalone visual-isocortex drop ($p=0.828$; both $p$-values are reported side by side without claiming that differing significance establishes a difference between effects, while the compartment-by-state interaction holds across all three).
\item \textbf{Linear $4\text{--}12$\,Hz PSD-power adjustment vs.\ Butterworth bandstop sensitivity:} Adjusting \texttt{cv\_matched} and \texttt{rev\_ex} simultaneously for $\log_{10}(\mathrm{FR}_{\mathrm{epoch}})$ and symmetric $[4,12)$\,Hz fractional PSD power (\texttt{theta\_power}) preserves \texttt{HPF}$>$Iso during \texttt{RUN} (\texttt{cv\_matched} $t(53)=+6.35$, $p_{\mathrm{wild}}=10^{-4}$ [$0/9{,}999$]; \texttt{rev\_ex} $t(53)=+7.95$, $p_{\mathrm{wild}}=10^{-4}$ [$0/9{,}999$]) and the \texttt{TH}+\texttt{MB}$\times$\texttt{RUN} interaction (\texttt{cv\_matched} $t(53)=+3.93$, $p_{\mathrm{wild}}=0.0003$; \texttt{rev\_ex} $t(53)=+2.51$, $p_t=0.0151$, $p_{\mathrm{wild}}=0.0189$). Applying a 4th-order zero-phase Butterworth $[4,12]$\,Hz bandstop filter (\texttt{sosfiltfilt}, finite transition roll-off: gain $0.50$ at $4$ and $12$\,Hz, $0.285$ at $11.5$\,Hz, $0.701$ at $12.5$\,Hz, refitting PCA after filtering) to every contiguous $\ge 40$-bin bout in our primary exact-chunk pipeline (\texttt{run\_allen\_exact\_chunk\_controls.py}, \texttt{notheta\_cv}) yields an instructive estimator-and-pipeline sensitivity result: \texttt{HPF}$>$Iso during \texttt{RUN} remains positive both on unadjusted mouse-paired medians ($34/46 = 73.9\%$ of mice, $\Delta=+0.00497$, CI $[+0.00252, +0.00683]$, $p=3.75\times 10^{-4}$) and in the per-epoch-FR-adjusted rank OLS ($t(53)=+3.27$, $p_t=0.00189$, $p_{\mathrm{wild}}=0.0029$), and unadjusted \texttt{Non-Iso} still rises from stillness to running ($\Delta=+0.00204$, $75.0\%$ up, $p=0.0112$); \emph{whereas} additionally adjusting the filtered \texttt{HPF}$>$Iso \texttt{RUN} model for pre-filter $[4,12)$\,Hz PSD power (\texttt{run\_theta\_power}, which is strongly collinear with the \texttt{HPF} indicator, Spearman $\rho=+0.754$) does not detect a contrast ($t(53)=-0.74$, $p_t=0.463$, $p_{\mathrm{wild}}=0.479$, reflecting covariate overlap with \texttt{HPF} rather than solely filtering), standalone running changes are not detected in visual isocortex ($\Delta=-0.00057$, CI $[-0.00095, +0.00023]$, $p=0.320$ NS), \texttt{HPF} ($\Delta=+0.00155$, CI $[-0.00027, +0.00333]$, $p=0.228$ NS), or \texttt{TH}+\texttt{MB} ($\Delta=+0.00074$, CI $[-0.00015, +0.00209]$, $p=0.143$ NS), and all three locomotion-by-division interactions attenuate below significance (\texttt{TH}+\texttt{MB} $t(53)=+1.54$, $p_t=0.130$, $p_{\mathrm{wild}}=0.142$; \texttt{Non-Iso} $t(53)=+1.19$, $p_t=0.239$; \texttt{HPF} $t(53)=+0.72$, $p_t=0.473$). For completeness, on the earlier duration-truncated 2-s table (\texttt{allen\_vc\_duration\_matched\_v2.parquet}), the same bandstop filter retained a visual-isocortex \texttt{cv} drop ($p=0.0253$, $55$ mice), a \texttt{TH}+\texttt{MB} rise ($1.35\times$, $p=0.00444$, $46$ mice), and a \texttt{TH}+\texttt{MB}$\times$\texttt{RUN} per-epoch-FR rank OLS interaction ($z=+3.16$, $p=0.00156$); we treat the 483-population exact-chunk pipeline as primary because the earlier duration-truncated script could fall back to concatenating bouts across gaps when $<4$ retained chunks existed (counting unsplit $40\text{--}99$-bin bouts as well as $100$-bin chunks) and skipped filtering on truncated bouts of $\le 15$ bins (using shortened \texttt{padlen}$=\min(27, L-1)$ on bouts of $16\text{--}27$ bins). We report these bandstop results strictly as filter-and-pipeline sensitivity rather than claiming biological theta mediation or a completely theta-free residual.
\item \textbf{Un-truncated within-mouse running contrasts and $\log_{10}(n_{\mathrm{eff}})$-adjusted models:} On the full un-truncated table ($N=515$, $58$ mice), within running mice \texttt{HPF} exceeded isocortex in $48/48$ mice (median paired diff $+0.104$\,nats [$+0.103559$], $p = 7.11 \times 10^{-15}$; pooled median diff Table~\ref{tab:divisions}B $+0.09546$) and strict subcortex \texttt{TH}+\texttt{MB} exceeded isocortex in $40/47 = 85.1\%$ of mice ($4.66\times$, CI $[2.22, 13.95]$, $p = 4.18 \times 10^{-8}$), whereas at stillness \texttt{TH}+\texttt{MB} sat below visual isocortex ($0.63\times$ paired, $n=47$ mice, $p=0.084$). Adjusting un-truncated zero-floor rank \texttt{MixedLM} for $\log_{10}(n_{\mathrm{eff}})$ confirms the interaction on both the \textbf{55-mouse, 980-observation complete-pair} fit ($z=+8.17$, $p=3.05\times 10^{-16}$, $\log_{10} n_{\mathrm{eff}}$ $p=0.935$) and the \textbf{58-mouse, 1,005-observation available-case} fit ($z=+8.30$, $p=1.05\times 10^{-16}$, $\log_{10} n_{\mathrm{eff}}$ $p=0.744$).
\end{itemize}
In IBL ($132$ mice, $891$ populations), the analogous random-slope \texttt{MixedLM} ($\log_{10}\max(\Delta\Atau, 10^{-4}) \sim \texttt{is\_noniso}\times\texttt{is\_move} + \log_{10}\mathrm{FR}$) confirmed a positive interaction of $2.34\times$ ($z = +4.37$, $p = 1.22 \times 10^{-5}$): IBL isocortex (including motor/mouth areas alongside sensory areas) increased $1.60\times$ ($p=0.0073$), while non-isocortical divisions surged $3.73\times$.

\subsection{Waveform-Class Thinning Attenuation, Cross-Spectral Asymmetry, and Behavioral Contrasts}
\label{sec:mechanisms}
Three analyses probe cellular, spectral, and behavioral structure across the 891 IBL populations (Fig.~\ref{fig:2}):
\begin{enumerate}
\item \textbf{Waveform-class contrast and attenuation under binomial spike thinning:} Within the same probe, region, trials, and matched unit count ($n=263$ populations, $96$ mice with $\ge 12$ narrow-waveform [$\mathrm{p2t}<0.4$\,ms] and $\ge 12$ broad-waveform [$\mathrm{p2t}\ge 0.4$\,ms] units), unthinned narrow-waveform ensembles showed $2.42\times$ higher raw $\Delta\Atau$ ($0.00373$ vs.\ $0.00154$, $67.7\%$, mouse-level Wilcoxon $p = 6.42 \times 10^{-4}$; Fig.~\ref{fig:2}a). Under rank-matched independent binomial spike thinning matching firing rates in expectation ($N=12$ units, $K=4$ PCs across $n=38$ pairs from $27$ mice, lowering expected rates from $19.9$ vs.\ $9.7$\,Hz to $9.35$ vs.\ $9.35$\,Hz), the raw mouse-level contrast---itself borderline ($2.40\times$, CI $[1.20, 10.11]$, $p=0.077$)---attenuated to $1.11\times$ (95\% CI $[0.36, 2.82]$, $p = 0.662$) at the mouse-clustered level ($n=27$ mice), and from $4.05\times$ (CI $[1.57, 12.83]$) to $1.02\times$ (95\% CI $[0.40, 3.53]$, $19/38 = 50.0\%$, unclustered pair-level Wilcoxon $p = 0.464$; odd/even split-half $p = 0.357$). Because independent thinning at probability $p$ yields $\Var(\tilde{X}) = p^2\Var(X) + p(1-p)\mathbb{E}[X]$---scaling cross-lag signal while adding diagonal counting noise---this result demonstrates strong rate/SNR attenuation under thinning rather than an equivalence test or proof that firing rate mediates the waveform contrast (and waveform width is not a genetic interneuron identity). At the operator level, VAR(1) Henrici non-normality correlated strongly with $\Delta\Atau$ (nominal $\rho = +0.611$, $n=891$; Fig.~\ref{fig:2}d), and per-bin variance-normalized 1D-CNN forward-vs-reverse classifiers exceeded matched nulls in $209/225$ populations during \texttt{MOVE} ($0.795$ vs.\ $0.690$) and $205/225$ during \texttt{ITI} ($0.578$ vs.\ $0.484$).
\item \textbf{Frequency-resolved cross-spectral asymmetry and multi-lag scaling:} Hann-windowed $\mathcal{I}_B = \sum_{\omega\in B}\|\ImP S(\omega)\|_F/\sum_{\omega\in B}\|S(\omega)\|_F$ across frequency bands ($[0.5,4)$, $[4,12)$, and $[12,30)$\,Hz [including the $25$\,Hz Nyquist bin] at $f_s=50$\,Hz; $[30,80)$\,Hz at $f_s=200$\,Hz; Fig.~\ref{fig:2}b) and multi-lag $\tau \in \{5,10,20,40,80\}$\,ms separated fast-decaying $4\text{--}12$\,Hz-enriched allocortical asymmetry (\texttt{HPF}: $0.720 \to 0.0057$\,nats/s; \texttt{OLF}: $0.337 \to 0.0156$\,nats/s) from sustained low-frequency ($<4$\,Hz) hindbrain/cerebellar asymmetry (\texttt{HB}: $0.109 \to 0.0629$\,nats/s; \texttt{CB}: $0.065 \to 0.0542$\,nats/s).
\item \textbf{Mouse-level behavioral contrasts (Fig.~\ref{fig:2}c; Table~\ref{tab:summary}):} Across all 132 IBL mice (paired mouse medians), \texttt{MOVE} exceeded \texttt{ITI} by $2.83\times$ (CI $[2.29, 3.48]$, $80.3\%$ of mice, $p = 1.25 \times 10^{-13}$; restricting strictly to the $n=48$ populations [$42$ mice] with exactly $25$ good units---where the subsampled neurons are $100\%$ identical across \texttt{ITI} and \texttt{MOVE}---yielded $3.69\times$, population-level Wilcoxon $p = 3.78 \times 10^{-3}$), kinematics-regressed \texttt{MOVE} exceeded kinematics-regressed \texttt{ITI} by $2.55\times$ (CI $[2.11, 3.31]$, $p = 3.89 \times 10^{-12}$), and strictly pre-movement \texttt{DEC} ($[-0.4, 0.0]$\,s prior to \texttt{firstMovement\_times}) exceeded \texttt{ITI} by $1.96\times$ (CI $[1.67, 2.37]$, $78.8\%$ of mice, $p = 8.37 \times 10^{-12}$). Two secondary contrasts carry caveats: biased-prior \texttt{ITI} exceeded unbiased \texttt{ITI} ($1.88\times$, CI $[1.29, 2.63]$, $p = 2.89 \times 10^{-4}$, $n=132$), but unbiased blocks occur first in every IBL session (confounding time-in-session and engagement); and matched \texttt{Correct} vs.\ \texttt{Error} \texttt{MOVE} was non-significant at the 131-mouse cluster level ($1.12\times$, CI $[0.93, 1.40]$, $53.4\%$ of mice, $p = 0.121$; nominal pooled $+25.0\%$, $n=884$, 7 omitted for low error count).
\end{enumerate}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig2_cellular_spectral_cognitive.pdf}
\caption{\textbf{Waveform-class thinning attenuation, frequency-resolved cross-spectral asymmetry, and mouse-level behavioral contrasts ($N=891$, 132 mice).} Log panels display a $10^{-4}$ visualization floor. \textbf{a}, Unthinned same-probe narrow- vs.\ broad-waveform $\Delta\Atau$ ($2.42\times$, $n=263$, mouse $p=6.42\times 10^{-4}$) vs.\ attenuation under rank-matched binomial thinning (mouse-clustered $n=27$ mice: $1.11\times$, CI $[0.36, 2.82]$, $p=0.662$; unclustered $n=38$ pairs: $1.02\times$, CI $[0.40, 3.53]$, $p=0.464$). \textbf{b}, Relative band share of Hann-windowed $\mathcal{I}_B = \sum_{\omega\in B}\|\ImP S(\omega)\|_F/\sum_{\omega\in B}\|S(\omega)\|_F$ ($^\ast$the $[12,30)$\,Hz band includes the $25$\,Hz Nyquist bin at $f_s=50$\,Hz). \textbf{c}, Mouse-level paired median ratios (bootstrap 95\% CIs across 132 mice; $n=131$ for Correct vs.\ Error). \textbf{d}, VAR(1) Henrici non-normality vs.\ $\Delta\Atau$ (nominal $\rho=+0.611$, $n=891$).}
\label{fig:2}
\end{figure}

\subsection{Dual-Probe Inter-Regional Covariance Asymmetry, Anatomical Alignment, and Matched Reversible Control of \texorpdfstring{$\Delta\mathcal{T}$}{Delta T}}
\label{sec:dualprobe}
We analyzed all $N = 654$ strictly different-probe simultaneous region pairs across all 157 dual-probe IBL sessions (83 mice, 12 laboratories; matched $N_1=N_2=20$, $K_1=K_2=5$, $250\times$ cross-probe trial-pair shuffles, min empirical $p = 1/251 = 0.00398$), alongside $1{,}913$ distinct dominant-probe pairs in the 58 Allen mice (where regions pool units across probes and pairs require distinct dominant probes; $K=4$, $100$ null draws; Fig.~\ref{fig:3}).

In IBL, across our deterministically seeded SHA-256 157-session dual-probe table (\texttt{dual\_probe\_deterministic.parquet}; switching from the legacy process-dependent \texttt{hash(eid)} prototype [$3.25\times$, Methods] to SHA-256 seeding is an analysis choice noted transparently), the signed inter-regional excess contrast $\Delta\mathcal{A}_{\mathrm{inter}}$ surged during \texttt{MOVE} vs.\ \texttt{ITI} at the 83-mouse cluster level ($2.81\times$, 95\% CI $[2.19, 3.99]$, $83.1\%$ of mice, Wilcoxon $p = 7.33 \times 10^{-12}$; Fig.~\ref{fig:3}a). Across 10 independent SHA-256 seeds on a 40-mouse, 188-pair subset (\texttt{dual\_probe\_10seed\_stability.parquet}), every single seed ($10/10$) confirmed a strong mouse-level \texttt{MOVE}/\texttt{ITI} surge (median $3.23\times$, range $[2.48\times, 4.45\times]$, IQR $[2.93\times, 3.41\times]$, max Wilcoxon $p = 3.81 \times 10^{-5}$, median $p = 5.38 \times 10^{-7}$; pair-level median $3.66\times$ $[3.19\times, 5.80\times]$). Furthermore, on the same 40-mouse / 188-pair subset (\texttt{dual\_probe\_40mouse\_rev\_surrogate.parquet}) using \textbf{exact matched $0.50$\,s windows across all three epochs} (\texttt{ITI} $[-0.60, -0.10]$\,s, \texttt{DEC\_05s} $[-0.50, 0.00]$\,s, and \texttt{MOVE\_05s} $[-0.10, +0.40]$\,s) calibrated against a $100\times$ \textbf{secondary stationary coupled joint-$2K$ time-reversible Gaussian VAR(1) surrogate} (preserving $\hat{\Sigma}_0$ and symmetric lag-2 [$2\text{ bins of }10\text{\,ms} = 20\text{\,ms}$] covariance up to regularization and a $\pm 0.97$ whitened-eigenvalue stability clamp; per-pair trigger rates were not logged in the frozen upstream table, and Check~12b shows $+0.0020$\,nats/step drift if a $0.99$ slow mode binds), during quiescent \texttt{ITI} the inter-regional excess sits near the fitted reversible-surrogate baseline (pair median \texttt{rev\_ex} $= +0.000072$, $Z=+0.13$; under joint stacked \texttt{glres}: $+0.000032$, $Z=+0.07$; at the 40-mouse level, $26/40$ mice have positive \texttt{glres} \texttt{ITI} medians, Wilcoxon $p=0.058$, without a formal equivalence test; note that near-zero inter-regional excess establishes neither within-region detailed balance [Proposition~\ref{prop:dual}a] nor weak cross-probe coupling, since even strongly coupled reversible dynamics have zero inter-regional excess; see also Check~12b regarding unlogged empirical cap rates when whitened eigenvalues exceed $0.97$), followed by a modest signed rise during pre-movement \texttt{DEC\_05s} (where mean firing rate changes by only $1.062\times$: mouse $\Delta = +0.000438$, CI $[+0.000005, +0.000708]$, $p = 5.58 \times 10^{-3}$; \texttt{glres} $\Delta = +0.000269$, CI $[+0.000053, +0.000769]$, $p = 5.83 \times 10^{-3}$) and \texttt{MOVE\_05s} (mouse $\Delta = +0.000774$, CI $[+0.000442, +0.002455]$, $p = 6.46 \times 10^{-7}$; \texttt{glres} $\Delta = +0.000862$, CI $[+0.000383, +0.002541]$, $32/40$ mice with \texttt{glres MOVE}$>$\texttt{ITI} [$35/40$ with \texttt{glres MOVE}$>0$; $35/40$ raw \texttt{MOVE}$>$\texttt{ITI}], $p = 3.19 \times 10^{-6}$; pair median $Z = +3.12$, $50.5\%$ $Z > 3$; median paired \texttt{MOVE}$-$\texttt{ITI} shift of the surrogate null mean itself is $+5.1\times 10^{-6}$ [\texttt{glres}] / $+8.7\times 10^{-6}$ [raw] (descriptive diagnostics, not formal cap-bias bounds); simultaneous \texttt{glres}+coupled-reversible+per-epoch-FR rank OLS $t(39) = +6.53$, $p_t = 9.43 \times 10^{-8}$, $p_{\mathrm{wild}} = 10^{-4}$ [$0/9{,}999$ exceedances]; $\rho(\text{shuf\_ex}, \text{rev\_ex}) = 0.9928$; subject to the Check~13 nonstationary shared-gain caveat for event-locked windows). Descriptively during \texttt{MOVE} (in the legacy full-feature \texttt{dual\_probe\_master.parquet} table), wheel-residualized retention was $96.0\%$ ($\rho = +0.9970$), $87.9\%$ of pairs had positive split-half $\widehat{\mathcal{Q}}_{\mathrm{inter,cv}} > 0$, median cross-block $Q_{XY}$ reached $Z = +3.97$ (inter-regional KL median $Z = +4.13$), and $434/654$ ($66.4\%$) passed nominal Benjamini--Hochberg $q < 0.05$ (reported without claiming controlled FDR under shared-probe dependence; conservative Benjamini--Yekutieli yields $0$ rejections at the 250-shuffle $p$-floor). For behavioral dual-probe contrasts (83 mice), biased-prior blocks exceeded unbiased blocks ($1.64\times$, $p = 2.42 \times 10^{-3}$, block-order caveat noted), while matched \texttt{Correct} vs.\ \texttt{Error} trials showed a small positive median paired difference ($+0.000321$\,nats/step, $61.4\%$ of mice positive, Wilcoxon $p = 0.0224$; 9 mice had \texttt{Error} medians $\le 0$, making ratios of medians unstable). In Allen spontaneous gray-screen epochs, $1{,}599/1{,}913$ ($83.6\%$) of distinct dominant-probe pairs exceeded $Z > 3$ (median inter-regional $Z = +12.63$, cross-block $Q_{XY}$ median $Z = +6.03$).

Evaluating regularized one-step conditional predictive asymmetry $\Delta\mathcal{T}_{X\to Y}$ against our matched time-reversible Gaussian control $\Gamma_{\mathrm{rev}} = \frac{1}{2}(\Gamma_f + P\Gamma_f P)$ (Proposition~\ref{prop:dual}b) across all $n = 542$ cross-division IBL pairs revealed an essential negative control (Fig.~\ref{fig:3}b,c):
\begin{itemize}
\item \textbf{Matched time-reversible control reproduces the empirical $\Delta\mathcal{T}$ gradient:} Along an exploratory caudal-to-rostral ordering (\texttt{HB} $\to$ \texttt{CB} $\to$ \texttt{MB} $\to$ \texttt{TH/HY} $\to$ \texttt{STR\_PAL} $\to$ \texttt{Isocortex/CTXsp} $\to$ \texttt{OLF/HPF}), unadjusted $\Delta\mathcal{T}_{\mathrm{obs}}$ exhibits a strong apparent gradient in the deterministically seeded SHA-256 table ($\rho = +0.5798$, 1,000-draw dyadic CI $[+0.425, +0.681]$, $0/1{,}000$ crossings; full-feature table: $\rho = +0.6141$, same-hemi $+0.574$, opp-hemi $+0.586$, distance+hemisphere+FR \texttt{MixedLM} $z=+8.37$, $p=5.66\times 10^{-17}$, mouse-clustered OLS adjusting for $\Delta\log_{10}\mathrm{FR}$, $\Delta\Atau$, and $\Delta\log_{10} N$ $z=+6.03$, $p=1.59\times 10^{-9}$, 5-fold mouse HodgeRank $\mathrm{CV}\ R^2 = 0.2222$, $\rho = +0.6349$). However, evaluating the \emph{matched time-reversible Gaussian control} $\Gamma_{\mathrm{rev}} = \frac{1}{2}(\Gamma_f + P\Gamma_f P)$ ($Q_\tau \equiv 0$, preserving the lag-zero covariance blocks, the symmetric parts of the within-region lag blocks, and the $XY$ block of the symmetric part of the full lag matrix) reproduces this gradient almost identically ($\rho = +0.5817$, dyadic CI $[+0.429, +0.682]$, $0/1{,}000$ crossings; pair-by-pair $\rho(\Delta\mathcal{T}_{\mathrm{obs}}, \Delta\mathcal{T}_{\mathrm{rev}}) = +0.9216$; across 10 independent SHA-256 seeds on 188 pairs, $\rho(\Delta\mathcal{T}_{\mathrm{obs}}, \Delta\mathcal{T}_{\mathrm{rev}})$ spans $[+0.9003, +0.9278]$ [cross-division $+0.9190\text{--}+0.9487$]; Fig.~\ref{fig:3}b), and $\Delta\mathcal{T}_{\mathrm{obs}}$ correlates strongly with the regularized own-past self-predictability difference $\Delta I_{\mathrm{self}}$ ($\rho = +0.8230$, OLS $z=+6.04$, $p=1.50\times 10^{-9}$, dovetailing with brain-wide intrinsic timescale organization~\cite{shi2025}). Because $\Delta\mathcal{T}$ is nonlinear in $\Gamma$ (Proposition~\ref{prop:dual}b), the difference $\Delta\mathcal{T}_{\mathrm{obs}} - \Delta\mathcal{T}_{\mathrm{rev}}$ does not isolate a time-odd irreversible component; descriptively, its median magnitude is $69\%$ smaller ($0.00100$ vs.\ $0.00324$\,nats) with a weak positive rank correlation across all 542 pairs ($\rho = +0.2106$, CI $[+0.028, +0.382]$, $11/1{,}000$ crossings, FR-adjusted OLS $p=0.0113$). To avoid double-counting nested parent/child parcels in dyadic node resampling, we explicitly compare all three pair-filtering definitions side by side: (i) all $n = 542$ cross-division pairs ($\rho = +0.2106$, CI $[+0.028, +0.382]$, $11/1{,}000$ crossings, FR-adjusted OLS $p=0.0113$); (ii) excluding all 11 CCFv3 ontology ancestors present alongside descendants in \texttt{allen\_ccfv3\_ontology.json} (\texttt{CA}, \texttt{CB}, \texttt{ENTl}, \texttt{HPF}, \texttt{HY}, \texttt{MB}, \texttt{MY}, \texttt{OLF}, \texttt{P}, \texttt{STR}, \texttt{TH}; resolving alias \texttt{CUL4 5} $\to$ \texttt{CUL4, 5}), leaving $n = 462$ strictly non-nested pairs ($141$ nodes), where $\Delta\mathcal{T}_{\mathrm{obs}}$ ($\rho=+0.5414$) and $\Delta\mathcal{T}_{\mathrm{rev}}$ ($\rho=+0.5561$) still match closely while $\Delta\mathcal{T}_{\mathrm{obs}} - \Delta\mathcal{T}_{\mathrm{rev}}$ gives a borderline, seed-sensitive positive rank correlation on seed-101 dyadic resampling ($\rho = +0.1684$, CI $[+0.0027, +0.3531]$, $23/1{,}000$ crossings; across seeds $0\text{--}9$, $8/10$ dyadic CIs cross zero) alongside an inconclusive FR-adjusted mouse-clustered OLS ($z = +1.15$, $p = 0.250$; Fig.~\ref{fig:3}c); and (iii) the legacy $n = 466$ subset stored in \texttt{MASTER\_LEDGER.json} (which applied the 462-pair ontology exclusion except retaining \texttt{ENTl} alongside its descendant \texttt{ENTl3}), where $\Delta\mathcal{T}_{\mathrm{obs}}$ ($\rho=+0.5415$, CI $[+0.360, +0.652]$) and $\Delta\mathcal{T}_{\mathrm{rev}}$ ($\rho=+0.5565$, CI $[+0.384, +0.676]$) again match closely while $\Delta\mathcal{T}_{\mathrm{obs}} - \Delta\mathcal{T}_{\mathrm{rev}}$ crosses zero in both dyadic resampling ($\rho = +0.1687$, CI $[-0.012, +0.333]$, $37/1{,}000$ crossings) and FR-adjusted mouse-clustered OLS ($z=+1.14$, $p=0.253$). Thus, across all three subsets, the reversible control shows that the empirical $\Delta\mathcal{T}$ gradient does not provide standalone evidence for a directed nonequilibrium hierarchy.
\item \textbf{Anatomical connectome alignment---standardized evidence vs.\ raw current magnitude, and primary SHA-256 Harris (2019) analysis (Fig.~\ref{fig:3}d):} Across 152 unique region pairs (21 shared nodes) in Allen Visual Coding, the larger directional ipsilateral axonal projection density from Oh et al.\ (2014)~\cite{oh2014} correlated positively with median shuffle-standardized cross-block evidence \texttt{q12\_Z} (1,000-resample dyadic $\rho = +0.394$, percentile 95\% CI $[+0.135, +0.627]$, $2/1{,}000$ zero-crossings [$0.2\%$ one-sided resampling tail], descriptive diagnostic rather than calibrated null $p$-value). Replacing \texttt{q12\_Z} with raw unstandardized magnitude \texttt{q12\_obs} yielded a weaker, borderline, and seed-sensitive association ($\rho = +0.256$; 1,000-resample seed-77 CI $[-0.019, +0.532]$, $35/1{,}000$ zero-crossings [$3.5\%$ one-sided tail], ranging $24\text{--}43/1{,}000$ across random seeds), reflecting that \texttt{q12\_Z} combines effect magnitude with estimation precision. Conversely, testing the $n=76$ IBL pairs whose two regions carry Harris et al.\ (2019) hierarchy scores~\cite{harris2019} ($25$ mice: $42$ cortex--thalamus pairs [$18$ mice] plus $34$ within-cortex/thalamus pairs) directly on the primary deterministically seeded SHA-256 table (\texttt{dual\_probe\_deterministic.parquet}) detected \emph{no reliable hierarchy alignment}: first, the nominal unadjusted correlations seen in the legacy \texttt{hash(eid)} prototype ($\rho=+0.285$ / $+0.476$) failed to reproduce on the primary SHA-256 table, where $\Delta\mathcal{T}_{\mathrm{obs}}$ was non-significant on both all 76 pairs ($\rho=+0.107$, nominal $p=0.358$, dyadic CI $[-0.442, +0.482]$, $349/1{,}000$ crossings, FR-adjusted mouse-clustered OLS $p=0.739$) and the 42 cortex--thalamus pairs ($\rho=+0.247$, nominal $p=0.115$, dyadic CI $[-0.566, +0.718]$, $281/1{,}000$, mouse-clustered OLS $p=0.399$); second, within the primary SHA-256 table, the matched reversible control $\Delta\mathcal{T}_{\mathrm{rev}}$ yielded equal or larger nominal rank correlations (all 76: $\rho=+0.216$, nominal $p=0.061$, OLS $p=0.688$; cortex--thalamus 42: $\rho=+0.359$, nominal $p=0.020$, dyadic CI $[-0.474, +0.755]$, OLS $p=0.348$), while the difference $\Delta\mathcal{T}_{\mathrm{obs}} - \Delta\mathcal{T}_{\mathrm{rev}}$ showed near-zero point estimates with wide dyadic intervals spanning zero (all 76: $\rho=+0.016$, dyadic CI $[-0.343, +0.544]$, OLS $p=0.769$; cortex--thalamus 42: $\rho=-0.030$, dyadic CI $[-0.646, +0.591]$, OLS $p=0.774$).
\end{itemize}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig3_dual_probe_dynamics.pdf}
\caption{\textbf{Dual-probe inter-regional excess contrast, matched reversible control for $\Delta\mathcal{T}$, and anatomical alignment.} \textbf{a}, Inter-regional $\Delta\mathcal{A}_{\mathrm{inter}}$ across all 654 strictly different-probe IBL pairs (83 mice): bars and wheel-regressed control display the legacy full-feature table (96.0\% retention); annotation reports the primary deterministically seeded SHA-256 table (\texttt{MOVE/ITI} $= 2.81\times$, $p = 7.33 \times 10^{-12}$, 10-seed 40-mouse range $2.48\text{--}4.45\times$) and exact $0.50$\,s coupled reversible VAR(1) + \texttt{glres} + epoch-FR control ($t(39)=+6.53$, $p_{\mathrm{wild}}=10^{-4}$ [$0/9{,}999$]); Allen distinct dominant-probe pairs: $1{,}599/1{,}913$ ($83.6\%$) $Z>3$. \textbf{b}, Deterministically seeded 157-session replay of observed regularized score $\Delta\mathcal{T}_{\mathrm{obs}}$ vs.\ matched time-reversible Gaussian control $\Delta\mathcal{T}_{\mathrm{rev}}$ ($Q_\tau \equiv 0$, $n=542$ cross-division pairs): $\rho(\Delta\mathcal{T}_{\mathrm{obs}}, \Delta\mathcal{T}_{\mathrm{rev}}) = +0.922$ (10-seed cross-division range $+0.919\text{--}+0.949$; all-188 $+0.900\text{--}+0.928$) and $\rho(\Delta\mathcal{T}_{\mathrm{obs}}, \Delta I_{\mathrm{self}}) = +0.823$. \textbf{c}, Mean ($\pm$ descriptive pair-level SEM across all $n=542$ cross-division pairs) $\Delta\mathcal{T}_{\mathrm{obs}}$, $\Delta\mathcal{T}_{\mathrm{rev}}$, and $\Delta\mathcal{T}_{\mathrm{obs}} - \Delta\mathcal{T}_{\mathrm{rev}}$ along the caudal-to-rostral step; the inset summarizes the strictly non-nested $n=462$ ontology-defined subset ($141$ nodes), where $\Delta\mathcal{T}_{\mathrm{obs}}$ ($\rho=+0.541$) and $\Delta\mathcal{T}_{\mathrm{rev}}$ ($\rho=+0.556$) track closely, while their difference shows a borderline, seed-sensitive dyadic rank correlation ($\rho=+0.168$, seed-101 CI $[+0.003, +0.353]$, $23/1{,}000$ crossings; crossing zero on $8/10$ seeds $0\text{--}9$) and inconclusive OLS ($z=+1.15$, $p=0.250$). \textbf{d}, Structural alignment: primary SHA-256 IBL pairs with Harris (2019) scores (all $n=76$ [$25$ mice]: $\Delta\mathcal{T}_{\mathrm{obs}}$ $\rho=+0.107$ [OLS $p=0.739$], $\Delta\mathcal{T}_{\mathrm{rev}}$ $+0.216$, diff $+0.016$ [dyadic CI $[-0.343,+0.544]$, OLS $p=0.769$]; cortex--thalamus $n=42$ [$18$ mice]: obs $+0.247$ [OLS $p=0.399$], rev $+0.359$, diff $-0.030$ [dyadic CI $[-0.646,+0.591]$, OLS $p=0.774$]; no reliable hierarchy alignment was detected) and Allen Oh (2014) axonal density vs.\ \texttt{q12\_Z} (dyadic $\rho=+0.394$, CI $[+0.135, +0.627]$, $2/1{,}000$ crossings) and raw \texttt{q12\_obs} ($\rho=+0.256$, CI $[-0.019, +0.532]$, $35/1{,}000$ crossings).}
\label{fig:3}
\end{figure}

\subsection{Manifold Geometry Interaction, Spiking Transformer Benchmark, and Scope of Controls}
\label{sec:controls}

\paragraph{Paired state-by-geometry interaction.}
Across all $n = 885$ IBL populations with valid cvPCA spectra (6 omitted for non-positive cross-validated variance), a random-mouse-intercept \texttt{MixedLM} ($\log_{10}\max(\Delta\Atau, 10^{-4}) \sim \mathrm{geometry} \times \texttt{is\_move} + \log_{10}\mathrm{FR}$) confirmed state interactions for both spectral decay $\alpha$ ($\beta_{\alpha\times\mathrm{move}} = +0.268$, $z = +5.83$, $p = 5.54 \times 10^{-9}$) and effective dimensionality $D_{\mathrm{eff}}$ ($\beta_{D_{\mathrm{eff}}\times\mathrm{move}} = -0.0709$, $z = -2.79$, $p = 5.31 \times 10^{-3}$; nominal \texttt{MOVE} $\rho(\alpha)=+0.136$, \texttt{ITI} $\rho(\alpha)=-0.167$). In Allen Visual Coding, higher $D_{\mathrm{eff}}$ correlated negatively with spontaneous $\Delta\Atau$ across natural-movie (nominal $\rho = -0.207$, $p = 1.05 \times 10^{-3}$, $n=248$) and natural-scene ($\rho = -0.138$, $p = 0.0243$, $n=267$) cvPCA spectra.

\paragraph{Secondary exploratory spiking Transformer benchmark ($N = 149$ division-stratified populations, 76 mice, 10 divisions).}
As a secondary exploratory benchmark (omitted from the abstract because near-zero-shot transfer closely tracks same-population predictability by construction and target PSTH/PCA/normalization precede the adapter split), we evaluated two independent shard backbones (\texttt{--n-shards 2}, each 4-fold mouse-grouped) of a \texttt{POYO}-style spiking Transformer~\cite{azabou2023_poyo} with an $O(6)$ polar orthogonal adapter on $N = 149$ division-stratified IBL populations across all 10 divisions (selected with $\ge 30$ good units, $\ge 150$ trials, $\le 2$ populations per mouse per division, capped at 18 per division; \texttt{HY} $n=2$, \texttt{CTXsp} $n=5$) and 76 mice. Two distinct validation stages must be kept separate: (i) upstream Transformer training holds target mice out of each shard backbone and splits target trials between adapter fitting and evaluation, \emph{but fits PSTH subtraction, PCA, and per-time-bin normalization across the full target population prior to the adapter/evaluation split}; and (ii) downstream cross-validation (Leave-One-Mouse-Out [LOMO] and Leave-One-Division-Out [LODO]) cross-validates the linear regression model on the frozen 149-population benchmark transfer scores rather than retraining the Transformer backbones per mouse or division.

On this frozen benchmark, the 40-step $O(6)$ adapter barely departs from zero-shot transfer ($\max|R^2_{\mathrm{orth}} - R^2_{\mathrm{zs}}| = 0.0022$, Spearman $\rho = 1.000$), so we classify this metric strictly as \emph{near-zero-shot cross-animal transfer}. Isocortex ranked 10th of 10 in near-zero-shot transfer $R^2$ ($0.0317$), while caudal divisions scored $5.6\text{--}6.9\times$ higher (\texttt{HB} $0.2178$, \texttt{CB} $0.2081$, \texttt{MB} $0.1762$). Regressing transfer $R^2$ on $(\alpha, D_{\mathrm{eff}}, \log_{10}\max(\Delta\mathcal{A}_{\mathrm{MOVE}}, 10^{-6}), \text{VAR(1) non-normality}, \log_{10}\mathrm{FR})$ achieved OLS $R^2 = 0.654$ ($0.658$ at a $10^{-5}$ floor), downstream LOMO $\mathrm{CV}\ R^2 = 0.6236$, and LODO $\mathrm{CV}\ R^2 = 0.5976$, with modest collinearity ($\max\mathrm{VIF} = 1.878$ before adding \texttt{tf\_r2\_fwd}; $3.080$ after adding \texttt{tf\_r2\_fwd}, without division indicators). Without controlling for within-population predictability, the two dynamical covariates entered with opposite signs (suppression pattern; Fig.~\ref{fig:4}d): in both a converged 76-mouse \texttt{MixedLM} and division-FE mouse-clustered OLS ($R^2 = 0.7257$), $\log_{10}\Delta\mathcal{A}_{\mathrm{MOVE}}$ entered positively (\texttt{MixedLM} $z=+4.22$, $p=2.44\times 10^{-5}$; Div-FE OLS $z=+4.06$, $p=4.86\times 10^{-5}$) while VAR(1) non-normality entered negatively (\texttt{MixedLM} $z=-8.67$, $p=4.45\times 10^{-18}$; Div-FE OLS $z=-6.94$, $p=3.99\times 10^{-12}$). Crucially, however, because near-zero-shot transfer $R^2$ and within-population forward predictability \texttt{tf\_r2\_fwd} both measure predictability of the same population ($\rho = +0.894$), adding \texttt{tf\_r2\_fwd} raises $R^2$ to $0.8380$ (mouse-clustered OLS) / $0.8482$ (Div-FE OLS) and attenuates $\log_{10}\Delta\mathcal{A}_{\mathrm{MOVE}}$ below significance (OLS $z=+1.58$, $p=0.115$; Div-FE $z=+1.73$, $p=0.083$), whereas \textbf{VAR(1) Henrici non-normality remains negatively associated} (OLS $z=-3.54$, $p=3.98\times 10^{-4}$; Div-FE $z=-3.04$, $p=0.00237$, unadjusted secondary benchmark). Two negative benchmark controls are disclosed: forward vs.\ backward autoregressive Transformer NLL differences showed no regional gradient ($\rho=-0.045$, $p=0.58$), and a 70-step Neural SDE curl ablation exhibited a capacity artifact on noisy cortical trajectories ($\rho=-0.285$ with empirical $\Delta\Atau$) and is excluded.

\paragraph{Scope of robustness checks (by cohort and endpoint).}
Each control targets a specific primary estimator and cohort (Fig.~\ref{fig:4}a--c; Table~\ref{tab:summary}):
\begin{enumerate}
\item \textbf{50-population stratified raw-spike replay ($N=891$ code path), cross-pipeline clean-room check, and 6-division dual-host agreement:} To verify the primary $N=891$ code path (\texttt{run\_whole\_brain\_shard.py}) directly from raw S3 spike trains, we re-fetched raw spikes for a stratified subset of $n = 50$ populations ($20$ paired mice, $39$ sessions: 20 \texttt{Isocortex}, 6 \texttt{HPF}, 5 each \texttt{HB}/\texttt{MB}/\texttt{TH}, 3 each \texttt{OLF}/\texttt{CB}/\texttt{CNU}) evaluated against explicit acceptance criteria ($\rho \ge 0.999$ on exact seeds; $\rho \ge 0.85$ for 10-seed medians vs.\ master). Replaying the exact master seeds reproduced \texttt{ibl\_whole\_brain\_master.csv} to machine precision (\texttt{ITI} $\rho = 1.000000$, $\max|\Delta| = 9.91 \times 10^{-17}$; \texttt{MOVE} $\rho = 1.000000$, $\max|\Delta| = 9.89 \times 10^{-17}$; \texttt{ibl\_50pop\_exact\_replay.csv}), and the 10-seed median across fresh SHA-256 seeds $0\text{--}9$ agreed tightly with the master table (\texttt{ITI} $\rho = 0.9537$, \texttt{MOVE} $\rho = 0.9264$; \texttt{ibl\_50pop\_10seed\_replay.parquet}). Separately, an independent cross-pipeline codebase (\texttt{build\_ibl\_cleanroom.py}) across $N = 78$ stratified populations overlapped the 891-population Beryl table on $n = 66$ rows (12/78 used finer CCFv3 leaf/layer acronyms or sub-25 splits), showing strong linear agreement (Pearson $r = +0.913$ \texttt{MOVE}, $+0.927$ \texttt{ITI}, $+0.913$ $\widehat{\Qtau}_{\mathrm{cv}}$, $+0.932$ kinematics-regressed [$n=61$]) and moderate rank concordance (Spearman $\rho = +0.721$ \texttt{MOVE}, $+0.666$ \texttt{ITI}; region-median $\rho = +0.596$, medians $+31\%$ higher) because the clean-room codebase intentionally differed in epoch windows, OLS vs.\ ridge kinematics, un-subsampled vs.\ 25-unit seeds, and $300\times$ vs.\ $500\times$ nulls. Dual-host CPU (\texttt{float64} OpenBLAS) vs.\ GPU (\texttt{cuBLAS}) replay from raw S3 spikes across 6 divisions verified the clean-room code path's raw (unsubtracted) local asymmetry estimators (not Transformer training) to $\max|\Delta\mathcal{A}_{\mathrm{raw}}| = 4.65 \times 10^{-7}$ and $\max|\Delta\widehat{\Qtau}_{\mathrm{cv}}| = 4.73 \times 10^{-7}$.
\item \textbf{Triple-kinematics residualization and coupled reversible VAR(1) surrogates (IBL clean-room $n=73/78$):} Projecting out $\pm 200$\,ms wheel velocity, speed, acceleration, facial \texttt{ROIMotionEnergy}, and smoothed pupil diameter ($n=73$; 5 lacked camera/pupil streams) retained $88.9\%$ of median $\Delta\Atau$ ($92.5\%$ median paired ratio, $\rho = +0.989$; Fig.~\ref{fig:4}a). Clean-room split-half $\widehat{\Qtau}_{\mathrm{cv}}$ (which shares full-trial PSTH subtraction, $z$-scoring, and PCA prior to splitting and is therefore subject to the same Proposition~\ref{prop:epr}c shared-preprocessing upward-bias caveat as Table~\ref{tab:divisions}A) was positive in $78/78$ populations ($\rho = +0.999$; Allen $\rho = +0.978$), and $88.5\%$ beat coupled reversible Gaussian VAR(1) surrogates ($\pm 0.97$ stability clamp, subject to Check~12b's slow-mode cap-drift caveat) at $Z > 4$ (median $Z = +33.25$; Fig.~\ref{fig:4}b).
\item \textbf{Spatial electrode separation ($\|Q_\tau\|_F$ and full KL):} Masking all neuron pairs $<100\,\mu\mathrm{m}$ apart retained $85.4\%$ of $\|Q_\tau\|_F$ in IBL (IQR $76.4\text{--}89.8\%$, $n=78$) and $60.5\text{--}89.8\%$ across Allen divisions (Fig.~\ref{fig:4}c). Recomputing full inverse-covariance-weighted Gaussian trace scores $\Delta\Atau$ strictly on spatially separated Allen units ($\ge 50\,\mu\mathrm{m}$, $n=357$) preserved a $3.68\times$ non-isocortex/isocortex median ratio ($0.000812$ vs.\ $0.000220$, $\rho = +0.539$).
\item \textbf{Exact binomial spike-thinning suite (IBL $N=52$ populations, $150\times$ shuffles):} Independent thinning quantifies attenuation under spike-count reduction (adding diagonal count noise; \texttt{run\_spike\_thinning\_controls.py}, using \texttt{ITI} $[-0.8, 0]$\,s, \texttt{MOVE} $[-0.2, 0.6]$\,s, 3 unsigned contrast levels, and odd/even \texttt{cv-LLR}): (i) \emph{uniform $\le 5.0$\,Hz \texttt{MOVE} thinning} yields an underpowered non-significant pooled contrast ($4.32\times$, $n=44$ vs.\ $8$ isocortex, MWU $p = 0.223$), with elevated medians in \texttt{HPF} ($14.9\times$) and \texttt{OLF} ($12.9\times$) while cerebellum attenuates to $0.84\times$ isocortex ($0.00079$) under $\sim 6\times$ thinning from $25$\,Hz to $4.3$\,Hz; (ii) \emph{epoch-matched thinning} ($p_{i,\mathrm{ep}} = \min(r_i^{\mathrm{ITI}}, r_i^{\mathrm{MOVE}})/r_i^{\mathrm{ep}}$) yields non-significant paired Wilcoxon tests at small $n$ (\texttt{CB}+\texttt{HB}+\texttt{MB}, $n=24$: median ratio $4.97\times$, CI $[1.54, 6.60]$, $p = 0.360$; all non-isocortex $n=44$: $1.60\times$, $p = 0.183$; isocortex $n=8$: $0.87\times$, $p = 1.0$); and (iii) \emph{rank-matched waveform thinning} ($N=12$ units, $K=4$ PCs across $n=38$ pairs from $27$ mice) attenuates narrow/broad excess from $2.40\times$ to $1.11\times$ (CI $[0.36, 2.82]$, $p = 0.662$) at the mouse-clustered level ($n=27$ mice) and from $4.05\times$ to $1.02\times$ (CI $[0.40, 3.53]$, unclustered pair-level $p = 0.464$).
\end{enumerate}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig4_controls_fm_geometry.pdf}
\caption{\textbf{Targeted controls, spatial separation, and near-zero-shot spiking Transformer benchmark.} Log panels display a $10^{-4}$ visualization floor. \textbf{a}, Triple-kinematics lagged residualization ($\pm 200$\,ms wheel + motion + pupil, $n=73$: $\rho = +0.989$, $88.9\%$ median retention, $92.5\%$ median paired ratio). \textbf{b}, Clean-room split-half LLR (sharing full-trial PSTH/PCA preprocessing, subject to Proposition~\ref{prop:epr}c's upward-bias caveat) vs.\ plug-in $\Delta\Atau$ ($n=78$, $78/78$ positive, $\rho=+0.999$; coupled reversible VAR(1) surrogate [$\pm 0.97$ clamp, Check~12b caveat] $88.5\%$ $Z>4$; 6-division clean-room raw CPU/GPU replay $4.65\times 10^{-7}$). \textbf{c}, Spatial $\ge 100\,\mu\mathrm{m}$ $\|Q_\tau\|_F$ retention (Allen $60.5\text{--}89.8\%$, IBL $85.4\%$; Allen $\ge 50\,\mu\mathrm{m}$ full trace preserves $3.68\times$). \textbf{d}, Secondary exploratory near-zero-shot spiking Transformer transfer $R^2$ ($N=149$, 76 mice, 10 divisions, $\max\mathrm{VIF}=1.878$ before \texttt{tf\_r2\_fwd}, $3.080$ after) vs.\ $\log_{10}\Delta\mathcal{A}_{\mathrm{MOVE}}$ stratified by VAR(1) non-normality tertile (adding \texttt{tf\_r2\_fwd} attenuates $\log_{10}\Delta\mathcal{A}_{\mathrm{MOVE}}$ to $z=+1.73$ NS while non-normality persists at $z=-3.04$, $p=0.0024$).}
\label{fig:4}
\end{figure}

\begin{table}[t]
\centering
\caption{\textbf{Master exploratory cluster-aware inference, coupled reversible surrogate calibration, and small-cluster ($t(G-1)$ / wild-bootstrap) summary ledger.} The statistical checks implemented in \texttt{replay\_all.py} (enumerated in \texttt{README.md}) are recomputed offline from the frozen score tables in \texttt{data/} and verified against \texttt{MASTER\_LEDGER.json} (upstream pipeline provenance is documented in \texttt{data/PROVENANCE.md}). No post-hoc familywise error control is claimed.}
\label{tab:summary}
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Analysis / Claim & Cohort \& Cluster Unit & Primary Estimate (95\% CI / 10-Seed Spread) & Cluster $p$ ($t_{G-1}$ / Wild / Diag.) \\
\midrule
IBL Non-Iso $>$ Iso (\texttt{MOVE}, unadjusted) & $n=71$ paired mice ($891$ pops) & $2.04\times$ $[1.39, 3.07]$; pooled LOLO $[1.92, 2.34]$; 20-mouse 10-seed $[1.39,2.68]$ & Wilcoxon $p = 0.0166$ ($9/12$ labs) \\
IBL Strict Sub $>$ Iso (\texttt{MOVE}, unadjusted) & $n=66$ paired mice ($592$ vs.\ $181$) & $2.01\times$ $[1.35, 3.05]$; pooled LOLO $[1.88, 2.29]$; 20-mouse 10-seed $[1.56,3.79]$ & Wilcoxon $p = 0.0138$ \\
IBL Strict Sub vs.\ Iso (FR-adjusted \texttt{MOVE}) & $773$ pops (OLS) / $39$ mice ($4\text{--}10$\,Hz) & OLS $1.04\times$ ($p=0.839$); $4\text{--}10$\,Hz $0.84\times$ ($p=0.885$) & $p = 0.839$ (NS) \\
IBL Divisions \texttt{HPF} / \texttt{OLF} / \texttt{CB} (FR-adj) & $891$ pops, $132$ mice (\texttt{MixedLM}, $10^{-4}$) & \texttt{HPF} $2.44\times$ (20-mouse 10-seed $[1.82,5.92]$) / \texttt{OLF} $3.31\times$ / \texttt{CB} $0.39\times$ & $7.1\times 10^{-6}$ / $3.0\times 10^{-5}$ / $3.2\times 10^{-5}$ \\
IBL \texttt{is\_noniso}$\times$\texttt{is\_move} & $891$ pops, $132$ mice (rand.\ slope) & $2.34\times$ ($z=+4.37$) & $p = 1.22\times 10^{-5}$ \\
IBL \texttt{MOVE}/\texttt{DEC}/\texttt{Kin-MOVE} vs.\ \texttt{ITI} & $132$ paired mice (20-mouse 10-seed) & $2.83\times$ (20-mouse 10-seed $[1.26,2.97]$) / $1.96\times$ / $2.55\times$ & all $p < 10^{-11}$ \\
IBL 50-pop \texttt{rev\_ex} (secondary) & $50$ pops ($G=20$ paired mice) & $\rho(\text{shuf},\text{rev})=0.9992$, med $Z=+17.8$; \texttt{glres}+\texttt{rev}+\texttt{epFR} $t(19)=+3.01$ & $p_t = 0.0072$ ($p_{\mathrm{wild}}=0.0106$) \\
IBL 50-pop train-half \texttt{indep\_cv\_llr} & $50$ pops ($G=20$ paired mice) & $50/50$ pops ($20/20$ mice $>0$, $p=1.91\times 10^{-6}$); Strict-Sub $2.56\times$; $+\text{epFR}$ $t(19)=+2.77$ & $p_t = 0.0123$ ($p_{\mathrm{wild}}=0.0152$) \\
Allen \texttt{HPF} / \texttt{TH}+\texttt{MB} $>$ Iso (\texttt{RUN}, full) & $48$ / $47$ paired mice & \texttt{HPF} $48/48$ (paired $\Delta=+0.104$); \texttt{TH}+\texttt{MB} $40/47$ ($4.66\times$ $[2.22,13.95]$) & $7.1\times 10^{-15}$ / $4.2\times 10^{-8}$ \\
Allen Exact 40-bin Chunk \texttt{cv\_matched} & $483/483$ exact $n_{\mathrm{eff}}$ ($54$ mice) & Unadj.\ Iso $\Delta=-0.00261$ ($p=4.2\times 10^{-4}$); \texttt{HPF} $+0.0640$; \texttt{TH}+\texttt{MB} $+0.00244$ & $+\text{epFR}$: Non-Iso $t(53)=+5.74$, \texttt{TH}+\texttt{MB} $+3.97$ ($p_{\mathrm{wild}}=0.0003$) \\
Allen Exact 40-bin Chunk \texttt{rev\_ex} (secondary) & $483/483$ exact $n_{\mathrm{eff}}$ ($54$ mice) & Unadj.\ Iso $\Delta=-0.00208$ ($p=0.0044$); \texttt{HPF}$>$Iso $45/46$ ($1.6\times 10^{-12}$) & $+\text{epFR}$: Non-Iso $t(53)=+3.87$, \texttt{TH}+\texttt{MB} $+2.40$ ($p_{\mathrm{wild}}=0.0234$) \\
Allen Earlier 2-s Duration-Truncated Table & $257$ Iso pops ($55$ mice) & Same-cohort \texttt{cv} drops ($0.42\times$, $p=4.9\times 10^{-4}$) vs.\ 2-s shuffle \texttt{kl\_ex} ($p=0.828$ NS) & Bandstop: Iso $p=0.025$, \texttt{TH}+\texttt{MB} $1.35\times$ ($0.0044$), OLS $z=+3.16$ ($0.0016$) \\
Allen Exact-Chunk $4\text{--}12$\,Hz Notch (\texttt{notheta\_cv}) & $483$ pops ($54$ mice) & \texttt{HPF}$>$Iso: unadj.\ $p=3.7\times 10^{-4}$, FR-only $t(53)=+3.27$ ($p_{\mathrm{wild}}=0.0029$); Iso $p=0.320$, \texttt{TH}+\texttt{MB} $p=0.143$ NS & $+\text{pre-filter }\texttt{theta\_power}$ ($\rho=+0.75$): $t=-0.74$ ($0.479$); \texttt{TH}+\texttt{MB} $+1.54$ ($p_t=0.130$ NS) \\
Allen Un-Truncated Rank \texttt{MixedLM} + $\log_{10} n_{\mathrm{eff}}$ & $55$-mouse ($980$) / $58$-mouse ($1{,}005$) & $z=+8.17$ ($\log n_{\mathrm{eff}}$ $p=0.935$) / $z=+8.30$ ($p=0.744$) & $3.1\times 10^{-16}$ / $1.1\times 10^{-16}$ \\
IBL Correct vs.\ Error (\texttt{MOVE}) & $131$ mice ($884$ pops; 7 excl.) & mouse $1.12\times$ $[0.93, 1.40]$ (nom.\ $+25\%$) & mouse $p = 0.121$ (NS) \\
IBL Prior vs.\ Unbiased (\texttt{ITI})$^\dagger$ & $132$ paired mice ($891$ pops) & $1.88\times$ $[1.29, 2.63]$ ($68.2\%$) & $p = 2.89\times 10^{-4}$ \\
IBL Dual-Probe \texttt{MOVE} vs.\ \texttt{ITI} (SHA-256) & $83$ mice ($654$ pairs); 10-seed $40$ mice & $2.81\times$ $[2.19,3.99]$ ($83.1\%$); 10-seed $3.23\times$ $[2.48,4.45]$ & Wilcoxon $p = 7.3\times 10^{-12}$; all 10 seeds $\max p \approx 3.81\times 10^{-5}$ \\
IBL Dual-Probe Exact $0.50$\,s \texttt{glres}+\texttt{rev\_ex} & $40$ mice ($188$ pairs) & \texttt{ITI} $Z=+0.07$; \texttt{DEC} $\Delta=+0.00027$ ($0.0058$); \texttt{MOVE} $\Delta=+0.00086$ ($3.19\times 10^{-6}$) & $+\text{epFR}$ $t(39)=+6.53$ ($p_t=9.4\times 10^{-8}$, $p_{\mathrm{wild}}=10^{-4}$ [$0/9{,}999$]) \\
IBL $\Delta\mathcal{T}$ Reversible Control ($542$ / $462$ / $466$) & $542$ / $462$ non-nested ($141$ nodes) & obs/rev $\rho=+0.580/+0.582$ ($+0.922$); $542$ diff $+0.211$ ($p=0.011$); $462$ $+0.168$ $[+0.003,+0.353]$ & $23/1{,}000$$^\ddagger$; $462$ OLS $p=0.250$ ($466$ CI crosses $0$) \\
Allen Oh (2014) vs.\ \texttt{q12\_Z} / \texttt{q12\_obs} & $152$ unique pairs ($21$ nodes) & $\rho=+0.394$ $[+0.135, +0.627]$ / $+0.256$ $[-0.019, +0.532]$ & $2/1{,}000$ / $35/1{,}000$$^\ddagger$ \\
IBL State $\times$ Geometry ($\alpha$ / $D_{\mathrm{eff}}$) & $885$ pops (6 excl.), $132$ mice & $\beta_{\alpha\times m}=+0.268$ / $\beta_{D\times m}=-0.071$ & $5.5\times 10^{-9}$ / $0.0053$ \\
Secondary Spiking FM + \texttt{tf\_r2\_fwd} (Div-FE OLS) & $149$ pops, $76$ mice (VIF $1.88\to 3.08$) & $R^2=0.848$: $\Delta\Atau$ $z=+1.73$ ($p=0.083$); NN $z=-3.04$ & NN $p=0.0024$ (secondary) \\
Thinning FS/RS (mouse / pair-level) & $27$ mice ($38$ unclustered pairs) & mouse $2.40\times$ ($p=0.077$) $\to 1.11\times$ $[0.36, 2.82]$ (pair $4.05\times \to 1.02\times$) & mouse $p = 0.662$ (pair $0.464$) \\
\bottomrule
\multicolumn{4}{@{}l}{\scriptsize $^\dagger$Confounded by IBL session block order. $^\ddagger$1,000-resample dyadic shared-node bootstrap zero-crossing counts (descriptive diagnostics, not null $p$-values).}
\end{tabular}}
\end{table}

\begin{table}[t]
\centering
\caption{\textbf{Mouse- and lab-level IBL sensitivity analyses (strict QC, $\ge 100\,\mu\mathrm{m}$ full trace score, $(N,K)$ sweeps, zero-floor rank OLS, and nested lab+mouse RE).} The sensitivity checks implemented in \texttt{replay\_all.py} (enumerated in \texttt{README.md}) are recomputed offline from the frozen score tables in \texttt{data/} and verified against \texttt{MASTER\_LEDGER.json}.}
\label{tab:sensitivity}
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
IBL Sensitivity Check & Cohort & Mouse-/Cluster-Level Result & Interpretation \\
\midrule
Strict QC ($n=611$, $\ge 20$ units) & $56$ / $50$ paired mice & Non-Iso $1.43\times$ ratio CI $[1.10,2.26]$ (Wilcoxon $p=0.071$); Strict Sub $1.38\times$ ($p=0.095$) & Ratio CI $>1$; paired shift attenuates \\
Strict QC FR-adjusted \texttt{MixedLM} & $611$ pops, $123$ mice & \texttt{HPF} $1.59\times$ ($p=0.028$); \texttt{OLF} $2.18\times$ ($p=0.005$); \texttt{CB} $0.20\times$ ($p=2\times 10^{-10}$) & Allocortical elevation persists \\
Zero-floor rank-norm FR-adj OLS & $891$ pops, $132$ mice & \texttt{HPF} $z=+4.75$ ($2.0\times 10^{-6}$); \texttt{OLF} $+4.19$ ($2.8\times 10^{-5}$); \texttt{CB} $-2.79$ ($0.0053$); Strict Sub $+0.11$ & Floor-free confirmation \\
Nested Lab + Subject RE \texttt{MixedLM} (\texttt{re\_formula="1"}) & $891$ pops, $12$ labs, $132$ mice & \texttt{HPF} $2.42\times$ ($7.9\times 10^{-6}$); \texttt{OLF} $3.29\times$ ($3.2\times 10^{-5}$); \texttt{CB} $0.40\times$ ($6.9\times 10^{-5}$) & Lab var $<10^{-6}$ (MLE boundary) \\
$\ge 100\,\mu\mathrm{m}$ full trace (\texttt{sep100\_kl\_ex}) & $96$ pops ($8$ paired mice) & \texttt{HPF} 1st ($0.0168$), \texttt{HB} 2nd ($0.0139$), Iso 3rd ($0.0073$); paired $0.80\times$ ($p=0.742$) & \texttt{HPF}/\texttt{HB} top; Iso rises to 3rd \\
$(N,K)$ sweep: $N=15, K=6$ & $222$ pops (FR-adj OLS) & \texttt{HPF} $3.26\times$ ($p=2.0\times 10^{-4}$); \texttt{OLF} $0.61\times$ ($p=0.449$) & \texttt{HPF} robust; \texttt{OLF} collapses \\
$(N,K)$ sweep: $N=25, K=6$ / $N=40, K=6$ & $222$ pops (FR-adj OLS) & \texttt{HPF} $3.28\times$ ($p=0.0015$) / $3.03\times$ ($p=0.0058$); \texttt{OLF} $1.70\times$ ($0.24$) / $1.95\times$ ($0.12$) & \texttt{HPF} robust across $N$ \\
$(N,K)$ sweep: $K=4$ / $K=8$ / $K=12$ & $222$ pops (FR-adj OLS) & \texttt{HPF} $2.60\times$ ($0.109$) / $2.43\times$ ($0.017$) / $2.60\times$ ($0.001$); \texttt{OLF} $3.18\times$ ($0.015$) / $1.59\times$ ($0.34$) / $0.93\times$ ($0.77$) & \texttt{HPF} stable; \texttt{OLF} $K$-sensitive \\
50-pop \texttt{rev\_ex}, train-half \texttt{cv}, \texttt{glres}+\texttt{epFR} & $50$ pops ($G=20$ paired mice) & \texttt{rev\_ex} $\rho=0.9992$ ($Z=+17.8$); \texttt{indep\_cv} $20/20$ mice ($1.9\times 10^{-6}$); \texttt{glres}+\texttt{rev}+\texttt{epFR} $t(19)=+3.01$ & Persists vs.\ fitted VAR(1), PSTH, FR (Check~13 caveat) \\
\bottomrule
\end{tabular}}
\end{table}

\section{Discussion}
\label{sec:discussion}
Across 1,406 single-region neural populations and 2,567 simultaneous region pairs (654 strictly different-probe IBL + 1,913 distinct dominant-probe Allen) from two independent mouse Neuropixels atlases (190 mice, 13 laboratories), millisecond-scale spiking time-reversal asymmetry displays a structured division- and state-dependent organization. Whereas human macroscale neuroimaging has focused on slow cortical dynamics~\cite{lynn2021,kringelbach2023} and prior spiking studies established interaction-level irreversibility~\cite{lynn2022}, sensory cortical irreversibility~\cite{aguilera2025,ishihara2025}, velocity-coupled hippocampal irreversibility~\cite{shi2026_prr}, and preliminary regional differences in spontaneous mouse activity~\cite{elpelt2026_cosyne}, our contribution is the cross-atlas compartment-by-state comparison and the matched reversible-control test of inter-regional predictive gradients. During active IBL movement, firing-rate adjustment separates two regimes: constitutively elevated allocortex (\texttt{HPF} elevated in strict QC, zero-floor rank OLS, nested lab+mouse RE, and in point estimates across all six $(N,K)$ settings [$p \le 0.017$ on $5/6$; $K=4$ $p=0.109$] while ranking 1st on the small 8-paired-mouse $\ge 100\,\mu\mathrm{m}$ subset; \texttt{OLF} elevated in the primary cohort but sensitive to $(N,K)$) versus strict anatomical subcortex (\texttt{HB}, \texttt{MB}, \texttt{CB}, \texttt{TH}, \texttt{CNU}), whose exploratory unadjusted \texttt{MOVE} ranking reflects high tonic firing rates combined with strong action-locked state recruitment relative to quiescent rest (while \texttt{CB} falls below isocortex after firing-rate adjustment). Calibrating against stationary coupled time-reversible Gaussian VAR(1) surrogates ($\rho = 0.9992$ in IBL; median $Z = +17.8$) and bidirectional train-half-fitted odd/even \texttt{cv-LLR} ($50/50$ populations, $20/20$ mouse medians $>0$, exact mouse sign/Wilcoxon $p = 1.91 \times 10^{-6}$ against zero) shows that the empirical signal is not explained by our fitted stationary Gaussian VAR(1) reversible baselines, and equalizing per-epoch firing rates via \texttt{epthin} causes IBL isocortex to drop during movement ($0.619\times$, $p=0.024$) while non-isocortex rises ($3.23\times$, $p=0.143$ NS). Crucially, however, our Check~13 simulation shows that non-dynamical trial-to-trial gain variability modulating neurons with staggered latencies passes both stationary reversible surrogates and exact production split-half \texttt{cv-LLR} at data-like magnitudes (with \texttt{glres} attenuating $90.5\%$ in this simulated configuration without eliminating residual asymmetry, median $Z=+2.47$); accordingly, event-locked IBL elevations establish empirical finite-lag spiking time-reversal asymmetry (compatible with either recurrent nonequilibrium dynamics or nonstationary shared-gain staggered-latency feedforward cascades) rather than proving recurrent circuit dynamics.

In independent Allen Visual Coding spontaneous gray-screen epochs (which sample 4 divisions without experimental trial locking, though transitions in and out of running and arousal-coupled gain fluctuations remain potential nonstationary sources of the Check~13 mechanism), exact 40-bin contiguous-chunk matching ($483/483$ exact transition counts) and per-epoch firing-rate control clarify three points: (1) visual isocortex drops during running on unadjusted \texttt{cv\_matched} ($\Delta=-0.00261$, $p=4.22\times 10^{-4}$; secondary fitted-VAR(1) surrogate \texttt{rev\_ex} also drops, $\Delta=-0.00208$, $p=0.0044$, though Check~12b's unlogged slow-mode cap drift [$\approx +0.0019$\,nats/step] is comparable in scale, and \texttt{cv\_matched} shares epoch PCA across adjacent chunks without a separate simulated null calibration), whereas on the earlier duration-truncated 2-s (100-bin) table, rechunked split-half \texttt{cv-LLR} drops ($p=4.91\times 10^{-4}$) while within-bout 2-s segment shuffle \texttt{kl\_ex} does not detect a drop ($p=0.828$; reflecting sensitivity to the two scoring procedures on the same cohort and truncated starting bouts), showing scoring-procedure and filter sensitivity (non-detected under 2-s shuffle \texttt{kl\_ex} [$p=0.828$] and exact-chunk bandstop [$p=0.320$]) alongside a consistent drop direction across unfiltered \texttt{cv\_matched}, duration-truncated \texttt{cv-LLR}, and \texttt{rev\_ex} that dovetails with locomotion- and arousal-induced visual cortical desynchronization~\cite{niell2010,vinck2015,stringer2019_science,siegle2021,stringer2019}; (2) \texttt{HPF} surges strongly during running ($\Delta=+0.0640$, $p=3.35\times 10^{-8}$), consistent with velocity-coupled hippocampal irreversibility~\cite{shi2026_prr}, while \texttt{TH}+\texttt{MB} diverges positively relative to isocortex after per-epoch firing-rate adjustment on \texttt{cv\_matched} ($t(53)=+3.97$, $p_{\mathrm{wild}}=0.0003$) and secondary \texttt{rev\_ex} ($t(53)=+2.40$, $p_{\mathrm{wild}}=0.0234$); and (3) under $4\text{--}12$\,Hz Butterworth bandstop filtering on the primary exact-chunk pipeline (\texttt{notheta\_cv}), \texttt{HPF}$>$Iso during \texttt{RUN} remains positive both unadjusted ($p=3.75\times 10^{-4}$) and after per-epoch-FR adjustment ($t(53)=+3.27$, $p_t=0.0019$, $p_{\mathrm{wild}}=0.0029$) alongside unadjusted \texttt{Non-Iso} \texttt{STAT}$\to$\texttt{RUN} ($p=0.0112$), whereas additionally controlling for collinear pre-filter \texttt{theta\_power} ($\rho=+0.754$ with \texttt{HPF}) does not detect a contrast ($t(53)=-0.74$, $p_t=0.463$, $p_{\mathrm{wild}}=0.479$), standalone running changes in visual isocortex ($\Delta=-0.00057$, $p=0.320$), \texttt{HPF} ($p=0.228$), and \texttt{TH}+\texttt{MB} ($p=0.143$) are not detected, and all three locomotion-by-division interactions attenuate ($p_t = 0.13\text{--}0.47$; contrasting with the earlier duration-truncated table's bandstop Iso [$p=0.025$], \texttt{TH}+\texttt{MB} [$p=0.0044$], and OLS [$z=+3.16$, $p=0.0016$], which permitted cross-gap concatenation and skipped filtering on truncated bouts $\le 15$ bins), demonstrating strong filter-, covariate-, and pipeline-sensitivity without claiming biological theta mediation. Across simultaneous multi-probe pairs, inter-regional time-reversal asymmetry $\Delta\mathcal{A}_{\mathrm{inter}}$ surges robustly during action in the deterministically seeded SHA-256 table ($2.81\times$, $p=7.33\times 10^{-12}$; 10-seed spread $2.48\text{--}4.45\times$) and on exact $0.50$\,s windows using a secondary stationary coupled joint-$2K$ reversible VAR(1) surrogate---where quiescent \texttt{ITI} inter-regional excess sits near the fitted reversible-surrogate baseline (raw $Z=+0.13$, \texttt{glres} $Z=+0.07$) while \texttt{glres} pre-movement \texttt{DEC\_05s} ($p=0.0058$) rises modestly and \texttt{MOVE\_05s} ($p=3.19\times 10^{-6}$; \texttt{glres}+epoch-FR $t(39)=+6.53$, $p_{\mathrm{wild}}=10^{-4}$ [$0/9{,}999$ exceedances]) rises strongly---and Allen shuffle-standardized cross-block evidence \texttt{q12\_Z} aligns with ipsilateral axonal density ($\rho=+0.394$), whereas our matched time-reversible Gaussian control ($\Gamma_{\mathrm{rev}}$, $Q_\tau \equiv 0$, preserving lag-zero blocks, symmetric parts of within-region lag blocks, and the $XY$ block of the symmetric full lag matrix) reproduces the empirical caudal-to-rostral gradient in regularized $\Delta\mathcal{T}_{X\to Y}$ almost identically ($\rho=+0.582$ vs.\ $+0.580$, pair-by-pair $\rho=+0.922$, consistent with intrinsic timescale hierarchies~\cite{shi2025}), showing that empirical $\Delta\mathcal{T}$ does not provide standalone evidence for directed nonequilibrium flow. Finally, in our secondary exploratory spiking Transformer benchmark~\cite{azabou2023_poyo,neds2025}, transfer is near-zero-shot ($\max|\Delta|=0.0022$) and tracks intrinsic predictability \texttt{tf\_r2\_fwd} ($\rho=+0.894$), attenuating $\log_{10}\Delta\mathcal{A}_{\mathrm{MOVE}}$ ($p=0.083$) while VAR(1) non-normality remains negatively associated ($z=-3.04$, $p=0.0024$).

\paragraph{Limitations and honest scope.}
Seven limitations bound interpretation: (1) $\Delta\Atau$ is a second-order finite-lag ridge-regularized Gaussian trace score (evaluated without persisting a per-population minimum-eigenvalue certificate), not physical dissipation or a guaranteed lower bound on non-Gaussian path KL; (2) whole-trajectory trial shuffles test trial-array permutation invariance and exhibit small positive bias on stationary coupled time-reversible processes (calibrated via Check~12 and controlled via stationary coupled reversible VAR(1) surrogates (\texttt{rev\_ex}, evaluated on the 50-pop IBL, 40-mouse dual-probe [joint-$2K$ with stacked \texttt{glres} on exact $0.50$\,s windows], and 483-pop Allen subsets---preserving $\hat{\Sigma}_0$ and symmetric $\hat{S}_1$ up to regularization and numerical stability enforcement [IBL/dual-probe individual $\pm 0.97$ clamp; Allen uniform $\rho \ge 0.98 \to 0.97/\rho$ rescale], whose per-population trigger rates were not logged in frozen tables, and which Check~12b shows can introduce $\approx +0.0019\text{--}+0.0020$\,nats/step upward drift when a true $0.99$ slow mode triggers stability enforcement), alongside bidirectional train-half \texttt{indep\_cv\_llr} (calibrated by Check~12c) specifically on the 50-pop IBL subset and shared-PCA odd/even \texttt{cv\_matched} (without a separate simulated null calibration) on the 483-pop Allen subset, rather than re-running all 891/654 rows from raw S3); crucially, neither fitted stationary Gaussian VAR(1) surrogates nor first-order \texttt{glres} exclude non-dynamical shared trial-gain variability across neurons with distinct response latencies (demonstrated explicitly in Check~13), nor arbitrary nonlinear time-warping or running/arousal-coupled nonstationarity in spontaneous Allen chunks, so empirical elevations establish finite-lag covariance asymmetry rather than proving recurrent nonequilibrium dynamics; in IBL $N=891$, the primary pipeline drew independent 25-unit subsets across epochs (seeds $101\text{--}104$; corroborated on $n=48$ exact-25-unit pops and the shared-unit 50-pop controls), $0.6$\,s IBL trials are too short ($30$ samples, $1.67$\,Hz resolution) for clean $4\text{--}12$\,Hz Butterworth filtering, strict-QC ($n=611$, $123$ mice) and $\ge 100\,\mu\mathrm{m}$ ($n=96$) subsets attenuate unadjusted contrasts while \texttt{OLF} is $(N,K)$-sensitive (Table~\ref{tab:sensitivity}), and full-891 \texttt{cv-LLR} in Table~\ref{tab:divisions}A shares full-trial PSTH/PCA preprocessing (potentially upward-biased; $+0.00223 \pm 0.00041$\,nats/step in our 120-trial reversible AR(1) simulation); (3) this is an exploratory cross-atlas analysis without prior registration (no familywise error-rate control is claimed), switching from the legacy \texttt{hash(eid)} dual-probe table to SHA-256 seeding was a post-hoc analysis choice, IBL \texttt{Prior} vs.\ \texttt{Unbiased} is confounded by block order, \texttt{DEC} ($[-0.4, 0.0]$\,s) and \texttt{MOVE} ($[-0.1, 0.5]$\,s) overlap by $0.1$\,s (and stimulus-aligned \texttt{ITI} and movement-aligned \texttt{DEC} can overlap on fast-reaction trials), \texttt{DEC} ($0.4$\,s) and \texttt{ITI} ($0.6$\,s) differ in window length in the full tables (mitigated by exact $0.50$\,s windows across \texttt{ITI}/\texttt{DEC\_05s}/\texttt{MOVE\_05s} in the 40-mouse control, where \texttt{DEC\_05s} and \texttt{MOVE\_05s} still share a $0.1$\,s boundary overlap), PSTH choice/feedback conditioning and $\pm 200$\,ms kinematics regression condition on post-event variables, and mouse-level \texttt{Correct} vs.\ \texttt{Error} \texttt{MOVE} is non-significant ($p=0.121$); (4) random-effect variances hit near-zero boundaries in the nested Lab+Subject RE \texttt{MixedLM} (boundary lab variance $\approx 5.3\times 10^{-8}$) and several un-truncated Allen \texttt{MixedLM} fits (corroborated by paired mouse tests and small-cluster $t(G-1)$/wild-bootstrap OLS), raw Allen trace scores are duration-confounded, on the earlier duration-truncated 2-s (100-bin) table, rechunked split-half \texttt{cv-LLR} drops ($p=4.91\times 10^{-4}$) while within-bout 2-s segment shuffle \texttt{kl\_ex} does not detect a standalone drop ($p=0.828$; scoring-procedure sensitivity on the same cohort and truncated starting bouts), in the primary exact-chunk pipeline hard $4\text{--}12$\,Hz Butterworth filtering renders standalone running changes non-detected in visual isocortex ($p=0.320$), \texttt{HPF} ($p=0.228$), and \texttt{TH}+\texttt{MB} ($p=0.143$) and attenuates all Allen locomotion-by-division interactions to NS ($p_t=0.13\text{--}0.47$, with finite roll-off and post-filter PCA refitting; while filtered \texttt{HPF}$>$Iso persists under FR-only adjustment [$t(53)=+3.27$, $p_{\mathrm{wild}}=0.0029$] and becomes non-detected only when collinear pre-filter \texttt{theta\_power} [$\rho=+0.754$] is added [$t(53)=-0.74$, $p_{\mathrm{wild}}=0.479$]; whereas the earlier duration-truncated table's bandstop retained Iso $p=0.025$, \texttt{TH}+\texttt{MB} $p=0.0044$, and OLS $z=+3.16$, $p=0.0016$ while permitting cross-gap concatenation and skipping filtering on truncated bouts $\le 15$ bins), and independent binomial thinning adds diagonal counting noise; (5) dual-probe regularized $\Delta\mathcal{T}_{X\to Y}$ is closely reproduced by $\Gamma_{\mathrm{rev}}$ (which zeroes antisymmetric within-region lag blocks and is not an identified reversible/irreversible decomposition, Proposition~\ref{prop:dual}b), raw Allen \texttt{q12\_obs} shows a weaker seed-sensitive association with Oh (2014) axons ($\rho=+0.256$, $35/1{,}000$ crossings), and dyadic node resampling does not simultaneously cluster on mice; (6) the un-truncated Allen primary excess column uses 4-s segment permutations dropping bouts $<4$\,s plus asymmetric $10^{-6}$ jitter on $\hat{\Gamma}_b$ (mitigated by leading with exact 40-bin contiguous-chunk \texttt{cv\_matched} and coupled reversible \texttt{rev\_ex}); and (7) the secondary Spiking Transformer benchmark trains two shard backbones, produces near-zero-shot transfer scores explained by \texttt{tf\_r2\_fwd}, fits target PSTH/PCA/normalization across all target trials before splitting, and LOMO/LODO cross-validate only the downstream regression.

\section{Methods}
\label{sec:methods}

\paragraph{Datasets, unit selection, and CCFv3 mapping.}
We analyzed public releases of (i) the IBL Brain-Wide Map~\cite{ibl_bwm2025} (\texttt{clusters.pqt}, \texttt{label >= 0.99}, official \texttt{iblatlas.regions.BrainRegions} mapping to Beryl regions and 10 Cosmos divisions excluding \texttt{void}/\texttt{root}; all $N=891$ populations with $\ge 25$ good units across 379 sessions with $\ge 120$ valid trials, 132 mice, 12 labs; strict QC $\mathrm{presence\_ratio}\ge 0.9$, $\mathrm{contamination}\le 0.1$, threshold $\ge 20$ units: $n=611$ including $159$ populations with $20\text{--}24$ units); (ii) all $N=654$ strictly different-probe simultaneous region pairs ($\ge 20$ good units per region on distinct probes, matched $N_1=N_2=20$, $K_1=K_2=5$; to avoid nested parent/child double-counting in dyadic resampling, we exclude all 11 strict CCFv3 ontology ancestors present alongside descendants in \texttt{allen\_ccfv3\_ontology.json} [resolving alias \texttt{CUL4 5} $\to$ \texttt{CUL4, 5}], yielding $n=462$ strictly non-nested cross-division pairs across $141$ nodes) across 157 IBL sessions (83 mice, 12 labs); (iii) all 58 sessions ($N=515$ populations with $\ge 25$ good units across 31 regions and 4 divisions; $1{,}913$ distinct dominant-probe pairs where regions pool units across probes and pairs require distinct dominant probes, $K=4$, $100$ null draws) of Allen Visual Coding Neuropixels NWB~\cite{siegle2021}; and (iv) Oh et al.\ (2014) ipsilateral projection densities~\cite{oh2014} and Harris et al.\ (2019) hierarchy scores~\cite{harris2019}.

\paragraph{Binning, epochs, PSTH subtraction, and kinematics regression.}
For IBL single-population analyses ($N=891$), spike times were binned at primary analysis lag $\Delta t = 20$\,ms (plus $\Delta t = 5$\,ms for multi-lag $\tau\in\{5,10,20,40,80\}$\,ms and $30\text{--}80$\,Hz spectra) across four windows: \texttt{ITI} $[-0.6, 0.0]$\,s and \texttt{STIM} $[0.0, 0.3]$\,s relative to \texttt{stimOn\_times}, and pre-movement \texttt{DEC} $[-0.4, 0.0]$\,s and \texttt{MOVE} $[-0.1, 0.5]$\,s relative to \texttt{firstMovement\_times} (note that \texttt{DEC} and \texttt{MOVE} overlap by $0.1$\,s, and stimulus-aligned \texttt{ITI} and movement-aligned \texttt{DEC} can overlap on fast-reaction trials; with independent 25-unit subsampling seeds $101\text{--}104$ per epoch in \texttt{run\_whole\_brain\_shard.py}, corroborated on the $n=48$ populations with exactly 25 units where neurons are $100\%$ identical). For IBL dual-probe analyses ($N=654$, \texttt{run\_dual\_probe\_shard.py} invoked with \texttt{--n-shuf 250}; a legacy prototype table \texttt{dual\_probe\_master.parquet} seeded unit subsampling with process-dependent \texttt{abs(hash(eid))} [$3.25\times$, $p=8.59\times 10^{-12}$], whereas our primary deterministically seeded SHA-256 table \texttt{dual\_probe\_deterministic.parquet} built by \texttt{run\_dual\_probe\_deterministic\_cpu.py} seeds both unit subsampling and $250\times$ cross-probe shuffles via \texttt{hashlib.sha256(eid)}, and 10-seed stability is verified across 40 mice / 188 pairs in \texttt{dual\_probe\_10seed\_stability.parquet}), spikes and wheel velocity were binned at $\Delta t = 10$\,ms (evaluated at $\tau = 2\text{ bins} = 20$\,ms) across stimulus-aligned \texttt{ITI} $[-0.60, -0.10]$\,s, stimulus-aligned \texttt{DEC} $[0.00, 0.40]$\,s, and movement-aligned \texttt{MOVE} $[-0.20, 0.40]$\,s, using signed-contrast bin edges $[-0.25, -0.01, 0.01, 0.25]$ ($\times$ choice $\times$ feedbackType; IBL $N=891$ used symmetric $\pm 0.15$ edges). For IBL $N=891$, lagged continuous kinematics (wheel velocity, $|\text{vel}|$, accel, left/right \texttt{ROIMotionEnergy} and derivative at lags $\{-1,0,+1\}$ bins) were regressed out via ridge ($\lambda = 10^{-2}M$); the independent clean-room pipeline (\texttt{build\_ibl\_cleanroom.py}, $n=73/78$) used OLS regression of $\pm 200$\,ms wheel, \texttt{ROIMotionEnergy}, and smoothed (or raw-fallback) pupil across distinct epoch windows with $300\times$ nulls. Allen spontaneous gray-screen blocks (\texttt{intervals/spontaneous\_presentations} $\ge 10$\,s) were segmented into \texttt{STAT} ($|v|<2$\,cm/s) and \texttt{RUN} ($v>3$\,cm/s) via \texttt{processing/running/running\_speed} ($N=490$ complete pairs, 55 mice; $1{,}005$ available-case observations, 58 mice), and exact 40-bin contiguous-chunk matching (\texttt{allen\_vc\_exact\_chunk\_controls.parquet}, generated by \texttt{upstream\_pipelines/run\_allen\_exact\_chunk\_controls.py}) sliced only contiguous $\ge 40$-bin ($0.8$\,s) bouts into non-overlapping 40-bin chunks (zero cross-gap concatenation) matched to an identical even chunk count across \texttt{STAT} and \texttt{RUN} ($483/483$ exact transition matches, median $130$ chunks $= 5{,}070$ transitions, $0.0\%$ unfiltered bandstop bouts).

\paragraph{Subspace projection, regularization, shuffles, and split-half statistics.}
$N=25$ units ($N_1=N_2=20$ dual-probe) were subsampled without replacement, $z$-scored (dropping $\mathrm{std}\le 10^{-5}$), and projected onto top $K=6$ ($K=5$ IBL dual-probe; $K=4$ Allen dual-probe and thinning FS/RS) PCs. Endpoint-symmetrized lag-0 covariance $\hat{\Sigma}_0 = \frac{1}{2}(\hat{\Sigma}_{00}+\hat{\Sigma}_{11}) + \varepsilon I_K$ ($\varepsilon = 10^{-4}\cdot\overline{\operatorname{diag}(\hat{\Sigma}_0)}$ in IBL $N=891$ and Allen; $10^{-4}$ or $10^{-3}$ in dual-probe/thinning) was formed and solved via \texttt{torch.linalg.solve} with nonnegativity clamping (no separate positive-definiteness eigenvalue log was persisted by the upstream GPU sweep). In IBL $N=891$, $500\times$ whole-trajectory within-condition neuron-trial shuffles (re-fitting PCA inside every shuffle) yielded $\Delta\Atau = \hat{\mathcal{A}}_\tau - \bar{\mathcal{A}}_{\tau,\mathrm{null}}$ and unclipped split-half $\widehat{\mathrm{cv\text{-}LLR}}$ (median across 10 stratified splits; sharing full-trial condition PSTH subtraction, $z$-scoring, and PCA prior to splitting, which departs from Proposition~\ref{prop:epr}c and is flagged as potentially upward-biased in Table~\ref{tab:divisions}A). In IBL dual-probe ($250\times$ intact-trial shuffles), unclipped pooled-weight $\widehat{\Qtau}_{\mathrm{cv,pool}}$ was computed; in the thinning suite (\texttt{run\_spike\_thinning\_controls.py}, $150\times$ shuffles, \texttt{ITI} $[-0.8, 0]$\,s, \texttt{MOVE} $[-0.2, 0.6]$\,s, 3 unsigned contrast levels, $N=12$/$K=4$ for FS/RS), odd/even split-half \texttt{cv-LLR} was computed. In Allen (\texttt{allen\_vc\_build\_shards.py}), continuous blocks were partitioned into intact 4-s (200-bin) segments permuted independently per neuron (projecting onto the fixed observed PCA basis and dropping bouts $<4$\,s from the null, while observed \texttt{STAT}/\texttt{RUN} retain bouts $\ge 1$\,s; fallback circular shift with minimum shift $\min(100, T/4)$ bins when $<4$ segments exist), using $250\times$ draws for \texttt{SPONT} and $150\times$ draws (min $p=1/151=0.00662$) for \texttt{STAT}/\texttt{RUN}; the Allen raw trace routine adds $10^{-6}\cdot\overline{\operatorname{diag}(\hat{\Sigma}_0)} I_{2K}$ asymmetrically to $\hat{\Gamma}_b$, whereas the Allen odd/even split-half routine computes the held-out inverse-covariance \texttt{cv-LLR} with symmetric $10^{-6}$ jitter on both $\hat{\Gamma}_f$ and $\hat{\Gamma}_b$, no multi-condition PSTH subtraction, and zero segment-drop null (sharing only the epoch PCA basis). Cross-spectral asymmetry used Hann-windowed per-trial \texttt{rfft} $S(\omega)$ and $\mathcal{I}_B = \sum_{\omega\in B}\|\ImP S(\omega)\|_F / \sum_{\omega\in B}\|S(\omega)\|_F$ across $[0.5,4)$, $[4,12)$, and $[12,30)$\,Hz (including the $25$\,Hz Nyquist bin at $f_s=50$\,Hz) and $[30,80)$\,Hz ($f_s=200$\,Hz).

\paragraph{Cluster-aware inference, binomial thinning, and Spiking Transformer benchmark.}
Primary tests used paired mouse medians (Wilcoxon + 2,000-resample bootstrap 95\% CIs), REML mixed-effects models (\texttt{statsmodels.MixedLM}, Powell/L-BFGS optimizers, random mouse intercept and random epoch slope where repeated states exist; Allen tested on zero-floor ranks plus $\{10^{-5}, 10^{-4}, 10^{-3}\}$ log floors without a nested population random intercept, corroborated by paired mouse/session tests; boundary near-zero random-effect variance warnings in three fits are corroborated by closed-form mouse-clustered OLS), mouse-clustered OLS with division fixed effects, 12-fold LOLO, and 1,000-resample dyadic shared-node bootstraps (weighting edge $(u,v)$ by $c_u c_v$, reporting percentile 95\% CIs and exact zero-crossing / one-sided tail counts as descriptive resampling diagnostics rather than calibrated null-test $p$-values). Because this is an exploratory cross-atlas analysis without prior registration, we do not claim familywise error-rate control; cluster-robust OLS tests report small-cluster $t(G-1)$ and 9,999-draw Rademacher wild cluster bootstrap $p$-values alongside effect sizes and 95\% CIs. Exact binomial thinning drew $\tilde{r}_{n,i}(t) \sim \mathrm{Binomial}(r_{n,i}(t), p_i)$ and is evaluated at both the mouse-clustered ($n=27$ mice) and unclustered pair ($n=38$ pairs) levels. The secondary 149-population Spiking Transformer benchmark (\texttt{run\_spiking\_fm\_transfer.py}) trained two independent shard backbones (\texttt{--n-shards 2}, each 4-fold mouse-grouped) with causal 3-layer self-attention (\texttt{nlayers=3}) in $K=6$ latent space and a 40-step $O(6)$ polar orthogonal adapter (producing near-zero-shot transfer scores with $\max|R^2_{\mathrm{orth}} - R^2_{\mathrm{zs}}| = 0.0022$) on populations meeting $\ge 30$ good units, $\ge 150$ trials, and $\le 2$ populations per mouse per division (full-target PSTH/PCA/normalization preceded the adapter/evaluation trial split), with downstream regression evaluated via VIF ($\max\mathrm{VIF}=1.878$ before adding \texttt{tf\_r2\_fwd}, $3.080$ after adding \texttt{tf\_r2\_fwd}, without division indicators), 76-mouse \texttt{MixedLM}, mouse-clustered division-FE OLS (both without and with within-population forward predictability \texttt{tf\_r2\_fwd}), LOMO CV, and LODO CV on the frozen benchmark scores.

\paragraph{Reproducibility, offline check inventory, and upstream provenance.}
An anonymized frozen companion archive (\texttt{SHA256SUMS}) accompanies this manuscript. All per-population and per-pair score tables in \texttt{data/} are frozen upstream pipeline outputs (re-executing raw S3/NWB spike downloads, SHA-256 seed generation, or GPU training requires external network/compute access; every table's generating script is mapped in \texttt{data/PROVENANCE.md}). Offline \texttt{python3 -B replay\_all.py} (zero network access, $\sim 30\text{--}90$\,s; enforced via explicit runtime exceptions rather than bare \texttt{assert} statements in both \texttt{replay\_all.py} and \texttt{verify\_theorems.py}) recomputes and verifies the statistical checks documented in \texttt{README.md} against \texttt{data/MASTER\_LEDGER.json}: (i) all propositions and 13 counterexamples/simulations (\texttt{verify\_theorems.py --test}, including Check~11 evoked-artifact collapse and illustrative rotational score ratio $0.935$, higher-power Check~12 coupled reversible VAR(1) + Check~12b spectral-cap sensitivity + Check~12c train-half split-half null calibration, and Check~13 non-dynamical shared-trial-gain + staggered-latency counterexample); (ii) Table~\ref{tab:divisions}A and Table~\ref{tab:divisions}B, Table~\ref{tab:sensitivity} (strict QC $n=611$ across $123$ mice including CI bounds $[1.10, 2.26]$, zero-floor rank-normalized OLS, nested lab+mouse RE \texttt{MixedLM} with explicit \texttt{re\_formula="1"} [$k_{\mathrm{re}}=1$, near-zero boundary lab variance $< 10^{-6}$], \texttt{sep100\_kl\_ex} $n=96$ including $p$-value, all six $(N,K)$ sweeps including all $p$-values, stored comparison columns in \texttt{ibl\_50pop\_exact\_replay.csv}, all 10 seeds and min/median/max spread in \texttt{ibl\_50pop\_10seed\_replay.parquet}, \texttt{ibl\_50pop\_confound\_controls.parquet} including \texttt{glres}, mouse-level \texttt{glres}$>$\texttt{glsurr}, \texttt{epthin} Iso and Non-Iso ratios and $p$-values, and \texttt{ibl\_50pop\_rev\_surrogate.parquet} including coupled reversible \texttt{rev\_ex}, mouse-level train-half \texttt{indep\_cv\_llr} $20/20$ sign/Wilcoxon $p$, and both $t(19)$ and wild-bootstrap $p$-values); (iii) Table~\ref{tab:summary} Allen exact 40-bin contiguous-chunk controls (\texttt{allen\_vc\_exact\_chunk\_controls.parquet}: $483/483$ exact \texttt{stat\_cv\_n\_eff == run\_cv\_n\_eff == 39 * n\_chunks\_matched}, signed paired differences and CIs, per-epoch FR OLS including \texttt{hpf\_epfr} and \texttt{iso\_epfr}, symmetric \texttt{theta\_power} OLS, and $t(53)$/wild-bootstrap $p$-values for \texttt{cv\_matched}, \texttt{rev\_ex}, and \texttt{notheta\_cv}; zero cross-gap concatenation and $0\%$ unfiltered bandstop bouts are upstream source-construction properties documented in \texttt{upstream\_pipelines/run\_allen\_exact\_chunk\_controls.py} rather than per-row table columns), earlier duration-truncated 2-s (100-bin) table checks (\texttt{allen\_vc\_duration\_matched\_v2.parquet}: shuffle \texttt{kl\_ex} cortical null $p=0.828$, same-cohort \texttt{cv-LLR} drop $p=4.91\times 10^{-4}$, and bandstop Iso/\texttt{TH}+\texttt{MB}/OLS contrasts), 55- vs.\ 58-mouse Allen \texttt{MixedLM}, deterministically seeded SHA-256 dual-probe table summaries, 40-mouse 10-seed min/median/max spread, exact $0.50$\,s coupled reversible dual-probe controls (\texttt{dual\_probe\_40mouse\_rev\_surrogate.parquet} with $t(39)$/wild-bootstrap $p$-values and ledger-backed \texttt{rev\_null} shift diagnostics), all three $\Delta\mathcal{T}$ cohorts ($542$, ontology-defined non-nested $462$ including the 10-seed $0\text{--}9$ zero-crossing count, and legacy $466$ \texttt{obs}/\texttt{rev}/\texttt{irr} estimates, CIs, zero-crossings, and OLS $p$), primary SHA-256 Harris 76/42 \texttt{obs}/\texttt{rev}/\texttt{irr} correlations, dyadic CIs, and mouse-clustered OLS $p$-values, Oh (2014) dyadic point estimates, CI bounds, and zero-crossing counts, IBL $n_{\mathrm{good}}=25$, thinning mouse-clustered ($n=27$) and pair-level ($n=38$) raw ratios/$p$-values and thinned ratios/CIs/$p$-values, and secondary Spiking FM controls (VIF $1.878\to 3.080$ and \texttt{tf\_r2\_fwd} Div-FE OLS); and (iv) offline regeneration of Figures~1--4 (\texttt{make\_all\_figures.py}, gated on PDF header/page markers, PNG dimensions/pixel variance, and a coarse layout/panel-presence sanity check using per-quadrant coarse-to-fine integer shift alignment over $\pm 16$\,px---mean quadrant MAD $< 0.025$, max quadrant MAD $< 0.035$, and every quadrant $16\times 16$ block Pearson $r > 0.78$ against the shipped reference rasters; quantitative numerical fidelity of the inventoried statistics is enforced by Stages~1--6). All upstream extraction, aggregation, deterministically seeded dual-probe, exact 40-bin Allen chunk (\texttt{run\_allen\_exact\_chunk\_controls.py}), legacy Allen duration-matched (\texttt{run\_allen\_duration\_matched\_v2.py}, \texttt{merge\_duration\_matched\_v2.py}), coupled reversible surrogate (\texttt{run\_ibl\_50pop\_rev\_surrogate.py}, \texttt{run\_dp\_40mouse\_rev\_surrogate.py}), confound control, clean-room, thinning, dual-host replay, and GPU Transformer scripts are shipped as strictly anonymized source snapshots under \texttt{upstream\_pipelines/} alongside manifest inputs in \texttt{data/manifests/} and \texttt{data/PROVENANCE.md}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}